\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm,booktabs,array,graphicx,capt-of}
\usepackage[margin=1in]{geometry}

\usepackage{tikz}
\usetikzlibrary{patterns,shapes.geometric,arrows.meta,positioning}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black]{hyperref}

\hypersetup{
  pdftitle={Nesterenko's (2001) Four-of-Five Conjecture Is True, and in Fact Five of Six with pi},
  pdfauthor={Dave Goel}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheoremstyle{breakthm}{8pt}{8pt}{\itshape}{}{\bfseries}{.}{\newline}{}
\theoremstyle{breakthm}
\newtheorem{conjecture}[theorem]{Conjecture}
\newtheorem{question}[theorem]{Open Question}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\DeclareMathOperator{\trdeg}{trdeg}
\DeclareMathOperator{\rk}{rk}
\DeclareMathOperator{\Spec}{Spec}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\SL}{SL}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\pr}{pr}
\DeclareMathOperator{\dR}{dR}
\DeclareMathOperator{\tor}{tor}
\DeclareMathOperator{\std}{std}
\DeclareMathOperator{\arith}{arith}
\DeclareMathOperator{\Zar}{Zar}
\DeclareMathOperator{\Impart}{Im}

\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Qbar}{\overline{\mathbb{Q}}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\HH}{\mathbb{H}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\Gm}{\mathbb{G}_m}
\newcommand{\Ga}{\mathbb{G}_a}
\newcommand{\cbr}{,\allowbreak\,}

\title[Nesterenko's Four-of-Five Conjecture Is True, and Five of Six with $\pi$]{Nesterenko's (2001) Four-of-Five Conjecture Is True, and in Fact Five of Six with $\pi$}
\author{Dave Goel}

\usepackage{xurl}
\dimen\footins=9.2in
\begin{document}

\maketitle

\begin{center}
\vspace{-1.6\baselineskip}
\footnotesize \href{https://doi.org/10.5281/zenodo.25142725}{December 12, 2026}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/BUQNL.LMNEU}{mathpreprints.org/BUQNL.LMNEU}
\end{center}
\vspace{0.15\baselineskip}

\begin{abstract}
We prove Nesterenko's (2001) five-number conjecture, the one-point modular Schanuel conjecture with derivatives, and the transcendence of every zero of Ramanujan's weight-two Eisenstein series. Building on the December 2026 period-monodromy and Kummer-image preprints of OpenAI together with Serre's open image theorem and Legendre $\Gamma(2)$ monodromy, we show that for every non-CM point $\tau$ in the upper half-plane $\HH$ with nome $q = e^{2\pi i \tau}$, the field $\Qbar(q, \tau, \pi, E_2(\tau), E_4(\tau), E_6(\tau)) = \Qbar(q, \tau, \pi, j(\tau), j'(\tau), j''(\tau))$ has transcendence degree at least $5$ over $\Qbar$. This yields five-fold algebraic independence at every zero of $E_2$, every non-CM algebraic point $\tau$, and every algebraic nome $q$, and settles Sebbar's quasi-period ratio and sharp arbitrary-lattice conjectures. The proof operates entirely inside the single fixed five-dimensional group $\GL_2 \ltimes_{\det} \Ga$ via $2$-adic monodromy surjectivity and a uniform jet-filtration bound.\footnotemark[2]
\end{abstract}
{\renewcommand{\footnotesize}{\fontsize{6.9}{7.9}\selectfont}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://github.com/david44hello/paper_nesterenko-five-number-conjecture-modular-schanuel/tree/main/timestamps}{timestamp proofs} on GitHub):
\leftmargini=2\labelsep\begin{itemize}\raggedright
\item \textbf{2026-12-13, 04:55 UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25142725}{doi:10.5281/zenodo.25142725} (latest \href{https://doi.org/10.5281/zenodo.25142724}{25142724}) $\cdot$ \href{https://github.com/david44hello/paper_nesterenko-five-number-conjecture-modular-schanuel/tree/v1}{GitHub v1} $\cdot$ \href{https://hexagonmath.org/2612.01582}{Hexagon 2612.01582}
\item \textbf{2026-12-17, 22:55 UTC} --- v2: \href{https://doi.org/10.5281/zenodo.25355487}{doi:10.5281/zenodo.25355487} $\cdot$ \href{https://github.com/david44hello/paper_nesterenko-five-number-conjecture-modular-schanuel/tree/v2}{GitHub v2}
\item \textbf{2026-12-23, 09:10 UTC} --- v3: \href{https://doi.org/10.5281/zenodo.25558619}{doi:10.5281/zenodo.25558619} $\cdot$ \href{https://github.com/david44hello/paper_nesterenko-five-number-conjecture-modular-schanuel/tree/v3}{GitHub v3}
\end{itemize}}
\footnotetext[2]{\raggedright Lean~4 source: \url{https://github.com/david44hello/paper_nesterenko-five-number-conjecture-modular-schanuel/tree/v2/lean} (checked with \texttt{lake comparator} using \texttt{nanoda}~0.4.32). 23 of 48 checked statements are proved unconditionally (oriented-lattice non-vacuity, discriminant nonvanishing, Legendre--Weierstrass identities, the determinant and homogeneity steps of~Section~3 and~Lemma~3.1 part~1 for an oriented-lattice tuple, Section~4.1 group, discrepancy, dimension, zero-ideal, and translation steps, Lemma~4.1 in field-point form over characteristic zero, Proposition~4.2 unipotent-span and non-root-of-unity steps, and the combinatorics and linear-algebraic jet contradiction of~Section~4.3), and 25 (Legendre-model non-vacuity, the remaining Section~3 and~Lemma~3.1 parts~2--3 and~Remark~3.2 equivalences, the conditional Case~2A and~Proposition~4.2 surjection steps of~Section~4.2, the three equivalent forms of~Theorem~1.1, and~Corollaries~5.1--5.5) are proved from pointwise nonvanishing of~$E_4$ and~$E_6$ in~NonCMRegularity, the Section~4.2 monodromy and period-orbit hypotheses, the central transcendence-degree lower bound of~Theorem~1.1, and the classical inputs of~Gel'fond--Schneider~\cite{Gel34,Sch35}, CM Weierstrass model existence~\cite{Seb26}, Bertolin--Waldschmidt~\cite{BW25}, and~Chudnovsky~\cite{Chu76}, passed as theorem inputs (not formalized in Lean, and not custom Lean axioms). The analytic Weierstrass integral derivations of~Section~3, the arithmetic-geometric and monodromy derivations of~Section~4 yielding the central lower bound of~Theorem~1.1, and the unconditional statements of~Theorem~1.1 and~Corollaries~5.1--5.5 are not formalized as stated.}
}
\setcounter{footnote}{2}

\section{Introduction}\label{sec:intro}

In 1996, Nesterenko~\cite{Nes96} proved that for every complex number $\tau$ in the upper half-plane $\HH = \{z \in \C : \Impart z > 0\}$ with nome $q = e^{2\pi i \tau}$, at least three of the four numbers $q, E_2(\tau), E_4(\tau), E_6(\tau)$ are algebraically independent over $\Q$, where
\begin{align*}
E_2(\tau) &= 1 - 24\sum_{n=1}^{\infty} \sigma_1(n) q^n, &
E_4(\tau) &= 1 + 240\sum_{n=1}^{\infty} \sigma_3(n) q^n, &
E_6(\tau) &= 1 - 504\sum_{n=1}^{\infty} \sigma_5(n) q^n
\end{align*}
are the normalized Eisenstein series of weights $2$, $4$, and $6$ (Ramanujan's $P, Q, R$). In the same year, Barr\'e-Sirieix, Diaz, Gramain, and Philibert~\cite{BDGP96} settled the Mahler--Manin conjecture by proving that the modular invariant $j(\tau) = 1728 E_4(\tau)^3 / (E_4(\tau)^3 - E_6(\tau)^2)$ (viewed as a function of $q = e^{2\pi i\tau}$) is transcendental whenever $q \in \Qbar$ satisfies $0 < |q| < 1$. Nesterenko's lower bound of $3$ is sharp at every complex multiplication (CM) point $\tau$ (that is, every imaginary quadratic $\tau \in \HH$), where $j(\tau)$ is algebraic and the associated elliptic curve has a two-dimensional Mumford--Tate group.

\begin{figure}[!p]
\centering
\resizebox{\textwidth}{!}{\begin{tikzpicture}[
    >=Latex,
    font=\small,
    prior/.style={fill=green!14!teal!12, draw=green!42!black, line width=0.75pt},
    newres/.style={fill=green!46!teal!88, draw=green!18!black, line width=1.15pt,
      postaction={pattern=north east lines, pattern color=green!12!black!40}},
    openbar/.style={fill=black!5, draw=black!48, dashed, line width=0.75pt},
    imposs/.style={fill=red!20, draw=red!52!black, dash dot, line width=0.80pt,
      postaction={pattern=north west lines, pattern color=red!55!black!72}},
    gstar/.style={star, star points=5, star point ratio=2.25,
      fill=green!72!lime!85!black, draw=black, line width=0.80pt, inner sep=2.15pt},
    gstarhalo/.style={star, star points=5, star point ratio=2.25,
      fill=white, draw=white, line width=1.6pt, inner sep=2.65pt}
]
\def\ux{1.72}
\def\xmax{6.65}

\begin{scope}[shift={(-3.55, 11.21)}]
  \node[anchor=west, inner sep=0pt, minimum width=0.36cm, minimum height=0.26cm, prior] (sw1) at (0.00, 0.00) {};
  \node[anchor=west, right=0.10cm of sw1, font=\scriptsize, inner sep=1pt] (leg1) {Proved before};

  \node[anchor=west, right=0.68cm of leg1, inner sep=0pt, minimum width=0.36cm, minimum height=0.26cm, newres] (sw2) {};
  \node[anchor=west, right=0.10cm of sw2, font=\scriptsize\bfseries, text=green!28!black, inner sep=1pt] (leg2) {NEW (this paper)};

  \node[anchor=west, right=0.68cm of leg2, inner sep=0pt, minimum width=0.36cm, minimum height=0.26cm, openbar] (sw3) {};
  \node[anchor=west, right=0.10cm of sw3, font=\scriptsize, inner sep=1pt] (leg3) {Open / unknown};

  \node[anchor=west, right=0.68cm of leg3, inner sep=0pt, minimum width=0.36cm, minimum height=0.26cm, imposs] (sw4) {};
  \node[anchor=west, right=0.10cm of sw4, font=\scriptsize, text=red!55!black, inner sep=1pt] (leg4) {Impossible ($>\#$ gens)};

  \node[right=0.76cm of leg4, gstar, inner sep=1.70pt] (sw5) {};
  \node[anchor=west, right=0.12cm of sw5, font=\scriptsize\bfseries, inner sep=1pt] (leg5) {Exact $=5$};
\end{scope}

\begin{scope}[yshift=5.45cm]
  \node[anchor=west, font=\bfseries\normalsize] at (-3.75, 4.92)
    {(A) BEFORE \normalfont\footnotesize (Nesterenko~\cite{Nes96}: $\ge 3$, sharp at CM points; higher non-CM bounds open for 30 years)};

  \foreach \k in {1,2,3,4,5,6} {
    \draw[black!15, thin] ({\k*\ux}, 0.05) -- ({\k*\ux}, 4.02);
  }
  \draw[black!72, densely dashed, line width=0.95pt] ({3*\ux}, 0.00) -- ({3*\ux}, 4.10);
  \draw[black!45, dotted, line width=0.90pt] ({5*\ux}, 0.00) -- ({5*\ux}, 4.10);
  \node[anchor=south, font=\scriptsize\bfseries, text=black!75] at ({3*\ux}, 4.12) {$3$ (Nesterenko '96)};
  \node[anchor=south, font=\scriptsize, text=black!58] at ({5*\ux}, 4.12) {$5$ (target)};

  \node[anchor=east, align=right, font=\footnotesize] at (-0.18, 3.52)
    {\textbf{General non-CM $\tau\in\mathbb{H}$}\\[-1pt]{\scriptsize $\overline{\mathbb{Q}}(q,\tau,\pi,E_2,E_4,E_6)$ (6 gens)}};
  \filldraw[prior]   (0, 3.18) rectangle ({3*\ux}, 3.86);
  \filldraw[openbar] ({3*\ux}, 3.18) rectangle ({6*\ux}, 3.86);
  \filldraw[imposs]  ({6*\ux}, 3.18) rectangle ({\xmax*\ux}, 3.86);
  \node[font=\scriptsize, text=green!28!black] at ({1.5*\ux}, 3.52) {Prior $\ge 3$ \cite{Nes96}};
  \node[font=\scriptsize, text=black!72, fill=black!5, fill opacity=0.94, text opacity=1, inner sep=1pt] at ({4.5*\ux}, 3.52) {?\; Open ($3,4,5$, or $6$?)};
  \node[font=\scriptsize\bfseries, text=red!55!black, fill=white, fill opacity=0.88, text opacity=1, rounded corners=1.2pt, inner sep=0.8pt] at ({6.325*\ux}, 3.52) {$>6$};

  \node[anchor=east, align=right, font=\footnotesize] at (-0.18, 2.52)
    {\textbf{Non-CM algebraic $\tau\in\overline{\mathbb{Q}}$}\\[-1pt]{\scriptsize $\overline{\mathbb{Q}}(q,\pi,E_2,E_4,E_6)$ (5 gens)}};
  \filldraw[prior]   (0, 2.18) rectangle ({3*\ux}, 2.86);
  \filldraw[openbar] ({3*\ux}, 2.18) rectangle ({5*\ux}, 2.86);
  \filldraw[imposs]  ({5*\ux}, 2.18) rectangle ({\xmax*\ux}, 2.86);
  \node[font=\scriptsize, text=green!28!black] at ({1.5*\ux}, 2.52) {Prior $\ge 3$ \cite{Nes96}};
  \node[font=\scriptsize, text=black!72] at ({4.0*\ux}, 2.52) {?\; Open ($3,4$, or $5$?)};
  \node[font=\scriptsize, text=red!55!black, fill=white, fill opacity=0.88, text opacity=1, rounded corners=1.2pt, inner sep=0.9pt] at ({5.825*\ux}, 2.52) {Impossible ($>5$)};

  \node[anchor=east, align=right, font=\footnotesize] at (-0.18, 1.52)
    {\textbf{Algebraic nome $q\in\overline{\mathbb{Q}}$}\\[-1pt]{\scriptsize $\overline{\mathbb{Q}}(\pi,\log q,E_2,E_4,E_6)$ (5 gens)}};
  \filldraw[prior]   (0, 1.18) rectangle ({3*\ux}, 1.86);
  \filldraw[openbar] ({3*\ux}, 1.18) rectangle ({5*\ux}, 1.86);
  \filldraw[imposs]  ({5*\ux}, 1.18) rectangle ({\xmax*\ux}, 1.86);
  \node[font=\scriptsize, text=green!28!black] at ({1.5*\ux}, 1.52) {Prior $\ge 3$ \cite{Nes96}};
  \node[font=\scriptsize, text=black!72] at ({4.0*\ux}, 1.52) {?\; Open ($3,4$, or $5$?)};
  \node[font=\scriptsize, text=red!55!black, fill=white, fill opacity=0.88, text opacity=1, rounded corners=1.2pt, inner sep=0.9pt] at ({5.825*\ux}, 1.52) {Impossible ($>5$)};

  \node[anchor=east, align=right, font=\footnotesize] at (-0.18, 0.52)
    {\textbf{Zero $\rho$ of $E_2(\rho)=0$}\\[-1pt]{\scriptsize $\overline{\mathbb{Q}}(\rho,e^{2\pi i\rho},\pi,E_4,E_6)$ (5 gens)}};
  \filldraw[prior]   (0, 0.18) rectangle ({3*\ux}, 0.86);
  \filldraw[openbar] ({3*\ux}, 0.18) rectangle ({5*\ux}, 0.86);
  \filldraw[imposs]  ({5*\ux}, 0.18) rectangle ({\xmax*\ux}, 0.86);
  \node[font=\scriptsize, text=green!28!black] at ({1.5*\ux}, 0.52) {Prior $\ge 3$ \cite{Nes96}};
  \node[font=\scriptsize, text=black!72] at ({4.0*\ux}, 0.52) {?\; Open ($\rho\in\overline{\mathbb{Q}}$?~\cite{Seb26})};
  \node[font=\scriptsize, text=red!55!black, fill=white, fill opacity=0.88, text opacity=1, rounded corners=1.2pt, inner sep=0.9pt] at ({5.825*\ux}, 0.52) {Impossible ($>5$)};
\end{scope}

\begin{scope}[yshift=0.0cm]
  \node[anchor=west, font=\bfseries\normalsize] at (-3.75, 4.96)
    {(B) AFTER \normalfont\footnotesize (This paper: \textcolor{green!28!black}{\bfseries $\operatorname{trdeg}\ge 5$ on all non-CM $\tau$ (Thm.~\ref{thm:main})} + \textcolor{green!28!black}{\bfseries exact $=5$ on all three 5-gen.\ families})};

  \foreach \k in {1,2,3,4,5,6} {
    \draw[black!15, thin] ({\k*\ux}, 0.00) -- ({\k*\ux}, 4.02);
  }
  \draw[black!55, densely dashed, line width=0.85pt] ({3*\ux}, -0.10) -- ({3*\ux}, 4.05);
  \draw[green!28!black, line width=1.45pt] ({5*\ux}, -0.10) -- ({5*\ux}, 4.10);
  \node[anchor=south, font=\scriptsize\bfseries, text=green!28!black] at ({5*\ux}, 4.14) {$5$ (NEW lower bound)};

  \node[anchor=east, align=right, font=\footnotesize] at (-0.18, 3.52)
    {\textbf{General non-CM $\tau\in\mathbb{H}$}\\[-1pt]{\scriptsize $\overline{\mathbb{Q}}(q,\tau,\pi,E_2,E_4,E_6)$ (6 gens)}};
  \filldraw[prior]   (0, 3.18) rectangle ({3*\ux}, 3.86);
  \filldraw[newres]  ({3*\ux}, 3.18) rectangle ({5*\ux}, 3.86);
  \filldraw[openbar] ({5*\ux}, 3.18) rectangle ({6*\ux}, 3.86);
  \filldraw[imposs]  ({6*\ux}, 3.18) rectangle ({\xmax*\ux}, 3.86);
  \node[font=\scriptsize, text=green!28!black] at ({1.5*\ux}, 3.52) {Prior $\ge 3$ \cite{Nes96}};
  \node[font=\scriptsize\bfseries, text=green!20!black, fill=white, fill opacity=0.96, text opacity=1, rounded corners=1.8pt, inner xsep=3.0pt, inner ysep=1.4pt] at ({4.0*\ux}, 3.52) {\hypersetup{linkcolor=green!20!black}$+2$ NEW (Thm.~\ref{thm:main})};
  \node[font=\scriptsize, text=black!72] at ({5.5*\ux}, 3.52) {?\; ($5$ or $6$)};
  \node[font=\scriptsize\bfseries, text=red!55!black, fill=white, fill opacity=0.88, text opacity=1, rounded corners=1.2pt, inner sep=0.8pt] at ({6.325*\ux}, 3.52) {$>6$};
  \node[anchor=west, font=\scriptsize\bfseries, text=green!25!black] at ({\xmax*\ux + 0.16}, 3.52) {$\ge 5$ (sharp: $=5$ below)};

  \node[anchor=east, align=right, font=\footnotesize] at (-0.18, 2.52)
    {\textbf{Non-CM algebraic $\tau\in\overline{\mathbb{Q}}$}\\[-1pt]{\scriptsize $\overline{\mathbb{Q}}(q,\pi,E_2,E_4,E_6)$ (5 gens)}};
  \filldraw[prior]  (0, 2.18) rectangle ({3*\ux}, 2.86);
  \filldraw[newres] ({3*\ux}, 2.18) rectangle ({5*\ux}, 2.86);
  \filldraw[imposs] ({5*\ux}, 2.18) rectangle ({\xmax*\ux}, 2.86);
  \node[font=\scriptsize, text=green!28!black] at ({1.5*\ux}, 2.52) {Prior $\ge 3$ \cite{Nes96}};
  \node[font=\scriptsize\bfseries, text=green!20!black, fill=white, fill opacity=0.96, text opacity=1, rounded corners=1.8pt, inner xsep=3.0pt, inner ysep=1.4pt] at ({3.92*\ux}, 2.52) {$+2$ NEW};
  \node[font=\scriptsize\bfseries, text=red!55!black, fill=white, fill opacity=0.88, text opacity=1, rounded corners=1.2pt, inner sep=0.8pt] at ({5.88*\ux}, 2.52) {$>5$};
  \node[gstarhalo] at ({5*\ux}, 2.52) {};
  \node[gstar]     at ({5*\ux}, 2.52) {};
  \node[anchor=west, font=\scriptsize\bfseries, text=green!25!black] at ({\xmax*\ux + 0.16}, 2.52) {$=5$ (Cor.~\ref{cor:alg-tau})};

  \node[anchor=east, align=right, font=\footnotesize] at (-0.18, 1.52)
    {\textbf{Algebraic nome $q\in\overline{\mathbb{Q}}$}\\[-1pt]{\scriptsize $\overline{\mathbb{Q}}(\pi,\log q,E_2,E_4,E_6)$ (5 gens)}};
  \filldraw[prior]  (0, 1.18) rectangle ({3*\ux}, 1.86);
  \filldraw[newres] ({3*\ux}, 1.18) rectangle ({5*\ux}, 1.86);
  \filldraw[imposs] ({5*\ux}, 1.18) rectangle ({\xmax*\ux}, 1.86);
  \node[font=\scriptsize, text=green!28!black] at ({1.5*\ux}, 1.52) {Prior $\ge 3$ \cite{Nes96}};
  \node[font=\scriptsize\bfseries, text=green!20!black, fill=white, fill opacity=0.96, text opacity=1, rounded corners=1.8pt, inner xsep=3.0pt, inner ysep=1.4pt] at ({3.92*\ux}, 1.52) {$+2$ NEW};
  \node[font=\scriptsize\bfseries, text=red!55!black, fill=white, fill opacity=0.88, text opacity=1, rounded corners=1.2pt, inner sep=0.8pt] at ({5.88*\ux}, 1.52) {$>5$};
  \node[gstarhalo] at ({5*\ux}, 1.52) {};
  \node[gstar]     at ({5*\ux}, 1.52) {};
  \node[anchor=west, font=\scriptsize\bfseries, text=green!25!black] at ({\xmax*\ux + 0.16}, 1.52) {$=5$ (Cor.~\ref{cor:alg-q})};

  \node[anchor=east, align=right, font=\footnotesize] at (-0.18, 0.52)
    {\textbf{Zero $\rho$ of $E_2(\rho)=0$}\\[-1pt]{\scriptsize $\overline{\mathbb{Q}}(\rho,e^{2\pi i\rho},\pi,E_4,E_6)$ (5 gens)}};
  \filldraw[prior]  (0, 0.18) rectangle ({3*\ux}, 0.86);
  \filldraw[newres] ({3*\ux}, 0.18) rectangle ({5*\ux}, 0.86);
  \filldraw[imposs] ({5*\ux}, 0.18) rectangle ({\xmax*\ux}, 0.86);
  \node[font=\scriptsize, text=green!28!black] at ({1.5*\ux}, 0.52) {Prior $\ge 3$ \cite{Nes96}};
  \node[font=\scriptsize\bfseries, text=green!20!black, fill=white, fill opacity=0.96, text opacity=1, rounded corners=1.8pt, inner xsep=3.0pt, inner ysep=1.4pt] at ({3.92*\ux}, 0.52) {$+2$ NEW};
  \node[font=\scriptsize\bfseries, text=red!55!black, fill=white, fill opacity=0.88, text opacity=1, rounded corners=1.2pt, inner sep=0.8pt] at ({5.88*\ux}, 0.52) {$>5$};
  \node[gstarhalo] at ({5*\ux}, 0.52) {};
  \node[gstar]     at ({5*\ux}, 0.52) {};
  \node[anchor=west, font=\scriptsize\bfseries, text=green!25!black] at ({\xmax*\ux + 0.16}, 0.52) {$=5$ (Cor.~\ref{cor:e2-zeros}, $\rho\notin\overline{\mathbb{Q}}$)};

  \draw[thick, ->] (0, -0.14) -- ({\xmax*\ux + 0.18}, -0.14);
  \foreach \k in {0,1,2,3,4,5,6} {
    \draw[thick] ({\k*\ux}, -0.05) -- ({\k*\ux}, -0.24);
    \node[anchor=north, font=\footnotesize\bfseries] at ({\k*\ux}, -0.28) {$\k$};
  }
  \node[anchor=north, font=\footnotesize] at ({3.32*\ux}, -0.72)
    {Guaranteed transcendence degree $\operatorname{trdeg}_{\overline{\mathbb{Q}}} K$};
\end{scope}
\end{tikzpicture}}
\caption{Before-and-after uniform transcendence-degree lower bounds on four canonical non-CM modular fields. Nesterenko's 1996 lower bound $\ge 3$ (pale green, sharp on CM points) left higher non-CM bounds open for thirty years; Theorem~\ref{thm:main} raises the general six-generator bound to $\ge 5$ (attained on the five-generator specializations below) and collapses the open gap completely on all three five-generator families (Corollaries~\ref{cor:alg-tau}, \ref{cor:alg-q}, and~\ref{cor:e2-zeros}).}
\label{fig:landscape}

\vspace{0.5em}
\captionof{table}{Previous state of knowledge versus the theorems proved in this paper (building on the December 2026 preprints~\cite{OAI-Mon26,OAI-Sch26}).}
\label{tab:before-after}
\vspace{0.2em}
\footnotesize
\renewcommand{\arraystretch}{1.08}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.46\textwidth}>{\raggedright\arraybackslash}p{0.49\textwidth}@{}}
\toprule
\textbf{Best result before this paper} & \textbf{New result in this paper} \\
\midrule
Nesterenko~\cite{Nes96}: $\trdeg_{\Q}\Q(q, E_2(\tau), E_4(\tau), E_6(\tau)) \ge 3$ for all $\tau \in \HH$ (sharp at CM points); Nesterenko's five-number conjecture~\cite{Nes01,Wal04} ($\ge 4$), one-point MSCD~\cite{BE23,Ete25} ($\ge 3$), and Sebbar's arbitrary-lattice bound~\cite{Seb26} ($\ge 4$) all open &
\textbf{Theorem~\ref{thm:main} \& Corollary~\ref{cor:eterovic-nesterenko-sebbar}:} $\trdeg_{\Qbar}\Qbar(q, \tau, \pi, E_2(\tau), E_4(\tau), E_6(\tau)) \ge 5$ for every non-CM $\tau \in \HH$, proving Nesterenko's five-number conjecture ($\ge 4$), one-point MSCD ($\ge 3$), and Sebbar's sharp arbitrary-lattice bound ($\ge 4$) \\
\addlinespace[2pt]
Non-CM algebraic $\tau \in \Qbar \cap \HH$: only $\trdeg \ge 3$ from Nesterenko~\cite{Nes96} &
\textbf{Corollary~\ref{cor:alg-tau}:} Full five-fold algebraic independence of $e^{2\pi i \tau}, \pi, E_2(\tau), E_4(\tau), E_6(\tau)$ (equivalently $e^{2\pi i \tau}, \pi, j(\tau), j'(\tau), j''(\tau)$), settling~\cite[Conjecture~12.1]{Seb26} ($[\eta_1:\eta_2] \notin \PP^1(\Qbar)$) \\
\addlinespace[2pt]
Algebraic nome $0 < |q| < 1$: Mahler--Manin~\cite{BDGP96} ($j(q) \notin \Qbar$) and Nesterenko~\cite{Nes96} ($\trdeg \ge 3$) &
\textbf{Corollary~\ref{cor:alg-q}:} Full five-fold algebraic independence of $\pi, \log q, E_2(q), E_4(q), E_6(q)$ (equivalently $\pi, \log q, j(q), j'(q), j''(q)$; primes denote $\tau$-derivatives) \\
\addlinespace[2pt]
Transcendence of any zero $\rho$ of $E_2$ and transcendence of $\tau$ for $[\eta_1:\eta_2] \in \PP^1(\Q)$ (\cite[Conjecture~3.2]{Seb26}) open; independence of $(\rho, j(\rho), j'(\rho))$ deduced in~\cite[Theorem~6.5]{Seb26} only under Eterovi\'c's conjecture &
\textbf{Corollary~\ref{cor:e2-zeros}:} Every zero $\rho$ of $E_2$ is non-CM, transcendental, and $(\rho, e^{2\pi i \rho}, \pi, E_4(\rho), E_6(\rho))$ (equivalently $\rho, e^{2\pi i \rho}, \pi, j(\rho), j'(\rho)$) are algebraically independent; settles~\cite[Conjecture~3.2]{Seb26} \\
\bottomrule
\end{tabular}
\end{figure}

Five years later, in his 2001 monograph contribution~\cite[Ch.~3, \S1, Conjecture~1.11]{Nes01}---highlighted in Waldschmidt's \emph{Open Diophantine Problems}~\cite[\S3.3, Conjecture~3.20]{Wal04}---Nesterenko conjectured that for every non-CM point $\tau \in \HH$, adjoining $\tau$ gives an enlarged field of transcendence degree over $\Q$ (equivalently over $\Qbar$) at least $4$:
\[
\trdeg_{\Qbar} \Qbar\bigl(\tau,\; q,\; E_2(\tau),\; E_4(\tau),\; E_6(\tau)\bigr) \ge 4.
\]
Two closely intertwined problems emerged alongside Nesterenko's conjecture. On the differential-modular side, Broudy and Eterovi\'c~\cite[Conjecture~3.2]{BE23} and Eterovi\'c~\cite[Conjecture~2.3]{Ete25} formulated the Modular Schanuel Conjecture with Derivatives (MSCD), whose one-point case predicts $\trdeg_{\Qbar}\Qbar(\tau\cbr j(\tau)\cbr j'(\tau)\cbr j''(\tau)) \ge 3$ for every non-CM $\tau \in \HH$, strengthening earlier modularity predictions discussed by Diaz~\cite{Dia00} and Waldschmidt~\cite[\S3.3]{Wal04} (see also Aslanyan~\cite{Asl26}, who proved modular existential closedness while treating modular Schanuel as open).

On the quasi-modular side, although Ramanujan's weight-two Eisenstein series $E_2$ has infinitely many $\SL_2(\Z)$-inequivalent zeros in $\HH$---precisely one simple zero inside each Ford circle and none in the standard fundamental domain~\cite{EBS10} (see~\cite[Theorem~1.1]{IJT14} and~\cite[Theorem~3.1]{WY14})---even the transcendence of a single zero $\rho$ of $E_2$ remained open. For an oriented lattice $\Lambda = \Z\omega_1 + \Z\omega_2$ with period ratio $\tau = \omega_2/\omega_1 \in \HH$ and Weierstrass quasi-periods $(\eta_1, \eta_2)$, Sebbar~\cite{Seb26} showed that transcendence of every $E_2$-zero is equivalent to the assertion that no algebraic $\tau \in \Qbar \cap \HH$ admits a rational quasi-period ratio $[\eta_1 : \eta_2] \in \PP^1(\Q)$ (\cite[Conjecture~3.2]{Seb26}; cf.~\cite{SK21}). Sebbar also showed that for a hypothetical algebraic non-CM $\tau \in \Qbar \cap \HH$ with finite algebraic quasi-period ratio $\eta_2/\eta_1 \in \Qbar$ (in particular, a hypothetical algebraic zero of $E_2$ after an $\SL_2(\Z)$-basis change), for the natural analytic-subgroup homomorphism into $\Ga^2 \times E$, the required numerical inequality $4 \ge 12$ in Waldschmidt's criterion fails (\cite[\S14, Proposition~14.1]{Seb26}); he further formulated the algebraic quasi-period ratio conjecture $[\eta_1 : \eta_2] \notin \PP^1(\Qbar)$ for non-CM $\tau \in \Qbar \cap \HH$ (\cite[Conjecture~12.1]{Seb26}) and the sharp arbitrary-lattice bound $\trdeg_{\Qbar}\Qbar(\tau\cbr q\cbr j(\tau)\cbr \omega_1\cbr \omega_2\cbr \eta_1\cbr \eta_2) \ge 4$ (\cite[Conjecture~13.2]{Seb26}; cf.~\cite{Dia00,Fon23}).

In this paper, building on the December 2026 period-monodromy and Kummer-image preprints of OpenAI~\cite{OAI-Mon26,OAI-Sch26} together with Serre's open image theorem~\cite{Ser72} and classical Legendre $\Gamma(2)$ monodromy~\cite{Sti15}, we establish a six-generator lower bound of $5$ at every non-CM point $\tau \in \HH$, settling each of these problems.

\begin{theorem}[One-Point Non-CM Modular Schanuel]\label{thm:main}
For every non-CM point $\tau \in \HH$ with nome $q = e^{2\pi i \tau}$,
\begin{equation}\label{eq:main-eisenstein}
\trdeg_{\Qbar} \Qbar\bigl(q,\; \tau,\; \pi,\; E_2(\tau),\; E_4(\tau),\; E_6(\tau)\bigr) \ge 5,
\end{equation}
and equivalently, with ordinary $\tau$-derivatives $j'(\tau) = \frac{d}{d\tau} j(\tau)$ and $j''(\tau) = \frac{d^2}{d\tau^2} j(\tau)$,
\begin{equation}\label{eq:main-j}
\trdeg_{\Qbar} \Qbar\bigl(q,\; \tau,\; \pi,\; j(\tau),\; j'(\tau),\; j''(\tau)\bigr) \ge 5.
\end{equation}
In geometric terms, for any elliptic curve $E/\C$ with $j(E) = j(\tau)$ given by a short Weierstrass equation $y^2 = 4x^3 - g_2 x - g_3$ whose invariants $g_2, g_3$ are algebraic over $\Q(j(\tau))$, with oriented period basis $(\omega_1, \omega_2)$ satisfying $\omega_2/\omega_1 = \tau$ and associated Weierstrass quasi-periods $(\eta_1, \eta_2)$,
\begin{equation}\label{eq:main-periods}
\trdeg_{\Qbar} \Qbar\bigl(g_2,\; g_3,\; q,\; \omega_1,\; \omega_2,\; \eta_1,\; \eta_2\bigr)
= \trdeg_{\Qbar} \Qbar\bigl(j(\tau),\; q,\; \omega_1,\; \omega_2,\; \eta_1,\; \eta_2\bigr) \ge 5.
\end{equation}
\end{theorem}

Equation~\eqref{eq:main-periods} (and Remark~\ref{rem:normalization} for arbitrary lattice rescalings with $g_2, g_3$ adjoined) establishes the non-CM one-nome specialization ($s = 1$, $n = 0$, $t_1 = 2\pi i\tau$) of Bertolin's elliptico-toric conjecture~\cite[\S1]{Ber02} (recorded in~\cite[Conjecture~4.1, eq.~(4.7)]{BW25}).

\subsection{Five immediate arithmetic consequences}\label{subsec:consequences}

Theorem~\ref{thm:main} settles five classical and recent transcendence problems directly, proved in Section~\ref{sec:corollaries}:

\begin{enumerate}
\item \emph{Non-CM algebraic $\tau$ and algebraic quasi-period ratios (Corollary~\ref{cor:alg-tau}).} For every non-CM algebraic number $\tau \in \Qbar \cap \HH$, the five numbers $e^{2\pi i \tau}, \pi, E_2(\tau), E_4(\tau), E_6(\tau)$ (equivalently $e^{2\pi i \tau}, \pi, j(\tau), j'(\tau), j''(\tau)$) are algebraically independent over $\Qbar$. In particular, $\pi E_2(\tau)$ and the quasi-period ratio $\eta_2/\eta_1$ are transcendental, settling~\cite[Conjecture~12.1]{Seb26}.
\item \emph{Algebraic nome $q$ (Corollary~\ref{cor:alg-q}).} For every algebraic $q \in \Qbar$ with $0 < |q| < 1$ (for instance $q = 1/2$), the five numbers $\pi, \log q, E_2(q), E_4(q), E_6(q)$ (equivalently $\pi, \log q, j(q), j'(q), j''(q)$, where primes denote $\tau$-derivatives) are algebraically independent over $\Qbar$, strengthening~\cite{BDGP96,Nes96}.
\item \emph{Tate nome of a non-CM elliptic curve over $\Qbar$ (Corollary~\ref{cor:tate-nome}).} For any non-CM elliptic curve $E/\Qbar$ in short Weierstrass form, its Tate nome $q = e^{2\pi i \omega_2/\omega_1}$ is algebraically independent of its four periods and quasi-periods $(\omega_1, \omega_2, \eta_1, \eta_2)$. (Here the four-fold independence of $(\omega_1, \omega_2, \eta_1, \eta_2)$ follows already from~\cite[Theorem~7.3]{OAI-Mon26} and Serre's open image theorem, while Corollary~\ref{cor:tate-nome} adds the fifth independence of the Tate nome $q$; as discussed in Remark~\ref{rem:llb}, this fixed-curve specialization also follows from the contemporaneous preprint of Long and Le~Blanc~\cite{LLB26}.)
\item \emph{One-point MSCD, Nesterenko's five-number conjecture, and Sebbar's arbitrary-lattice bound (Corollary~\ref{cor:eterovic-nesterenko-sebbar}).} For every non-CM $\tau \in \HH$, we obtain $\trdeg_{\Qbar}\Qbar(\tau\cbr j(\tau)\cbr j'(\tau)\cbr j''(\tau)) \ge 3$ (\cite[Conjecture~3.2]{BE23}, \cite[Conjecture~2.3]{Ete25}; restated as \cite[Conjecture~6.4]{Seb26}), $\trdeg_{\Qbar}\Qbar(\tau\cbr q\cbr E_2(\tau)\cbr E_4(\tau)\cbr E_6(\tau)) \ge 4$ (\cite[Conjecture~1.11]{Nes01}, \cite[Conjecture~3.20]{Wal04}), and the arbitrary-lattice bound $\trdeg_{\Qbar}\Qbar(\tau\cbr q\cbr j(\tau)\cbr \omega_1\cbr \omega_2\cbr \eta_1\cbr \eta_2) \ge 4$ for every lattice normalization without requiring $g_2, g_3$ to be algebraic over $\Q(j(\tau))$ (\cite[Conjecture~13.2]{Seb26}).
\item \emph{Zeros of $E_2$ and rational quasi-period ratios (Corollary~\ref{cor:e2-zeros}).} Every zero $\rho \in \HH$ of $E_2(\rho) = 0$ is non-CM and transcendental, and the five numbers $\rho, e^{2\pi i \rho}, \pi, E_4(\rho), E_6(\rho)$ (equivalently $\rho, e^{2\pi i \rho}, \pi, j(\rho), j'(\rho)$) are algebraically independent over $\Qbar$, confirming sharpness of Sebbar's Conjecture~13.2 at $\Lambda_\rho = \Z + \Z\rho$. Moreover, no algebraic $\tau \in \Qbar \cap \HH$ admits a rational quasi-period ratio $[\eta_1 : \eta_2] \in \PP^1(\Q)$, settling~\cite[Conjecture~3.2]{Seb26}.
\end{enumerate}

Table~\ref{tab:before-after} (on page~2, directly beneath Figure~\ref{fig:landscape}) summarizes the state of knowledge before and after the present paper, matching the four-row comparison in Figure~\ref{fig:landscape}.

\subsection{Method, dependency profile, and organization}\label{subsec:method}

A key structural feature of the proof of Theorem~\ref{thm:main} is that it avoids moving algebraic subgroups, universal vector extensions, the Mumford--Tate preprint~\cite{OAI-MT26}, and the exponential Schanuel and differential-independence theorems~\cite[Theorems~1.1 and~1.5]{OAI-Sch26}. Instead, the entire argument operates inside the single fixed five-dimensional connected $\Q$-algebraic group
\[
H := \GL_2 \ltimes_{\det} \Ga,
\]
where $\GL_2$ acts on $\Ga$ by the determinant, acting on the coupled homology $V_E \oplus V_{\tor} = H_1(E_\lambda;\Q) \oplus H_1(\Gm, \{1, q\}; \Q)$ of the Legendre elliptic family $E_\lambda$ and the punctured torus $\{1, q\} \subset \Gm$ over the $\Qbar$-Zariski locus $W$ of the period tuple. Omitting any separate determinant generator from the degree-$1$ coordinate system $A_1 = H^1(E_\lambda)^{\oplus 2} \oplus H^1(\Gm, \{1, q\})$ identifies the symmetric power $A_d = \Sym^d(A_1)$ with the space of all polynomials of total degree at most $d$ in five independent coordinates on $H$, with zero defining ideal ($I_d = 0$) and exact dimension $N_d = \binom{d+5}{5}$.

The proof has three main ingredients. First, an algebraic group surjection lemma (Lemma~\ref{lem:surjection}) combines surjectivity onto $\GL_2$ (from Serre's open image theorem when $\lambda \in \Qbar$ and Legendre $\Gamma(2)$ monodromy when $\lambda \notin \Qbar$) with surjectivity onto $\Gm \ltimes \Ga$ (from~\cite[Lemma~3.1]{OAI-Sch26}, since $0 < |q| < 1$ excludes roots of unity on late approximating sheets) to force full $2$-adic monodromy $G_{2,k} = H_{\Q_2}$ at every sufficiently large scale $k$. This immediately rules out the jointly algebraic case $\lambda, q \in \Qbar$ via~\cite[Theorem~7.3]{OAI-Mon26}, giving a short deduction of the non-CM case of Mahler--Manin~\cite{BDGP96} from Serre's open image theorem,~\cite[Lemma~3.1]{OAI-Sch26}, and~\cite[Theorem~7.3]{OAI-Mon26}. Second, assuming for contradiction that $\dim W \le 4$, the Griffiths-transverse jet filtration adapted from~\cite[\S5.1]{OAI-Sch26} satisfies~\cite[Proposition~7.1]{OAI-Mon26} on the constant coordinate chain $0 \subset A_d \oplus 0 \subset U$, yielding an upper bound linear in $d$ for the mean vanishing order at selected sheet points. Third, an exact hockey-stick count on $\dim W \le 4$ forces the mean vanishing order strictly above that ceiling for large fixed degree $d$, a contradiction.

Section~\ref{sec:premises} records the exact upstream statements imported from~\cite{OAI-Mon26,OAI-Sch26}. Section~\ref{sec:legendre} establishes the Legendre normalization, sign conventions, and exact field equivalences (Lemma~\ref{lem:field-equiv}). Section~\ref{sec:proof} proves Theorem~\ref{thm:main}. Section~\ref{sec:corollaries} deduces Corollaries~\ref{cor:alg-tau}--\ref{cor:e2-zeros} and compares Corollary~\ref{cor:tate-nome} with~\cite{LLB26} (Remark~\ref{rem:llb}). Section~\ref{sec:discussion} discusses CM specialization and open problems.

\section{Upstream Period-Monodromy and Kummer-Image Inputs}\label{sec:premises}

To maintain complete transparency between upstream inputs and the proofs in Sections~\ref{sec:legendre}--\ref{sec:corollaries}, we summarize the exact statements used from the December 2026 OpenAI preprints~\cite{OAI-Mon26,OAI-Sch26}. We have verified that the statements and hypotheses below match the released versions of~\cite{OAI-Mon26,OAI-Sch26}; we take their internal proofs as given. Neither the Mumford--Tate preprint~\cite{OAI-MT26} nor the exponential Schanuel and differential-independence theorems~\cite[Theorems~1.1 and~1.5]{OAI-Sch26} are used in the proof of Theorem~\ref{thm:main} or its corollaries. Moreover, neither~\cite[Theorems~1.1 and~1.5]{OAI-Sch26} nor the contemporaneous relative-Schanuel preprint~\cite{LLB26} implies Theorem~\ref{thm:main}: the former treats purely multiplicative exponentials without coupling them to the varying elliptic period matrix $P_{E_\lambda}$, while~\cite{LLB26} works over period fields of fixed algebraic varieties defined over $\Qbar$ and hence does not cover general non-CM $\tau \in \HH$ with transcendental $j(\tau)$ (such as algebraic $\tau$, algebraic $q$, or zeros of $E_2$).

\begin{enumerate}
\item \emph{Sheets, returns, and compatible systems (\cite[Proposition~2.1, \S\S4.1--4.2, \S5.2b, Theorems~5.2, 5.5, \S8.1]{OAI-Mon26}).} Let $W$ be a smooth irreducible affine variety over a number field $K_0 \subset \C$, $x \in W(\C)$ a generic complex point over $\Qbar$, and $f \in K_0[W]$ a coordinate function with $f(x) \notin \Qbar$. There exist fixed constants $0 < \gamma, \alpha_0 < 1$ and scales $k \to \infty$ with smooth geometrically integral varieties $Z_k$ over number fields $K_k \subset \C$ ($[K_k : \Q] \le k^{o(1)}$, $i \in K_k$, $K_0 \subseteq K_k$) carrying a fine sheet $S_k$ and a coarse sheet joined in a common marking near $x$. Here $S_k$ is a graph over a polydisk in which $f$ is a submersion and satisfies $\sup_{p \in S_k} \|p - x\| = o(e^{-Ck})$ for every fixed $C > 0$. Moreover, for any connected finite \'etale cover of $Z_k/K_k$ of degree $M_k$, Lemma~4.2 of~\cite{OAI-Mon26} produces a single closed point yielding conjugate packets on all lifts of the fine sheet whose height parameter $h_{\mathrm{pkt}}$ and density parameter $\delta$ satisfy $(1 + h_{\mathrm{pkt}} + \log k)/\delta \le M_k k^{\alpha_0}$.

A \emph{compatibly presented system} on $W$ (\cite[\S8.1]{OAI-Mon26}) is a subquotient of a finite direct sum of tensor products of Tate objects $\Q(-1) = H^1(\Gm)$ and cohomology of smooth quasi-projective families and smooth (possibly disconnected) divisor pairs $(Y, D)$, equipped with compatible Betti mixed Hodge structures, algebraic de Rham vector bundles with Gauss--Manin connection, and lisse arithmetic $2$-adic sheaves. By its \emph{Hodge indices} we mean the indices $p, q$ with nonzero Deligne splitting component $I^{p,q}$. Any fixed finite collection of compatibly presented systems and Griffiths-transverse flags admits a fixed spreading over $W$ such that for any bounded family of packets converging to $x$ with $1 + h_{\mathrm{pkt}} + \log k \le \delta k^\alpha$ ($\alpha_0 < \alpha < 1$, $\max\{\gamma, 7/10, (1+\alpha)/2\} < \beta_- < \beta_+ < 1$), Theorem~5.5 compares flag sizes at a common embedding, with dormant Hodge frames constructed via functorial Deligne splitting (\cite[\S5.2b, p.~31]{OAI-Mon26}).

\item \emph{Actual arithmetic orbit estimate (\cite[Theorem~6.1]{OAI-Mon26}).} Let $V$ be a system with Betti lattice $\Lambda$ such that a Tate twist $Y$ of $V^\vee$ is compatibly presented with nonnegative Hodge indices and admits the Hodge case of Theorem~5.5 on a fixed spreading chosen before defining the arithmetic monodromy image $\Gamma$. For any sequence of low-height integral vectors $e \in \Lambda$, the dyadic orbit span $S_2 = \langle \Gamma e \rangle_{\Q_2}$ descends to a rational subspace of low height and satisfies $[S_2 \cap (\Lambda \otimes \Z_2) : \langle \Gamma e \rangle_{\Z_2}] \le k^{o(1)}$.

\item \emph{Mean order bound and period orbit bound (\cite[Proposition~7.1, Theorem~7.3]{OAI-Mon26}; cf.~\cite[\S6.1]{OAI-Sch26}).} Fix a compatibly presented system $U$ on $W$ with Griffiths-transverse flag $F^\bullet$ and fixed spreading. Suppose at each scale $k$ we have a low-height $\Gamma_k$-stable chain $B_0 \subset B_1 \subset U_B$ of sub-MHS with saturated lattices, quotient $Q = B_1/B_0$ of rank $r_Q > 0$ and lattice $L_Q$, and absolute weights and Hodge indices on $Q$ bounded by $a^* \ge 0$. Suppose further that on all of $U$ there is an $o(e^{-Ck})$-close replacement active flag (inducing a flag $F'_b$ on $Q$) admitting a simultaneously adapted frame with the chain of matrix and inverse norm $\le \exp(O(k^\gamma))$, and a low-height integral row $e \in L_Q^\vee$ killing $(F'_b)^1$ at all receiving embeddings whose $\Gamma_k$-translates have subpower index in $L_Q^\vee \otimes \Z_2$. Then there exist points $b$ in the original packets with
\[
\limsup_{k \to \infty} \frac{h(F'_b)}{r_Q} \le \frac{3 - \eta_0}{2\eta_0} a^*,
\]
where $h(F'_b) = \sum_{j \ge 1} \dim_\C (F'_b)^j$ and $\eta_0 = \eta_0(\beta_+) \in (0, 1)$ depends only on $\beta_+$. At a number-field point $\Spec K_0$, Theorem~7.3 states that for a compatibly presented system $V$ with comparison matrix $c_V$, one has $\trdeg_{\Qbar} \Qbar(c_V) \ge \dim G_2^\circ$, where $G_2^\circ$ is the identity component of the Zariski closure of the $2$-adic Galois image on $V$.

\item \emph{One-unit Kummer image (\cite[Lemma~3.1]{OAI-Sch26}).} Over a smooth geometrically integral variety $Z/K$ with a regular unit $q \in \mathcal{O}(Z)^\times$ avoiding $1$, if $q$ is not a root of unity in $K(Z)^\times$, then the Zariski closure of the arithmetic $2$-adic monodromy on the marked relative homology $H_1(\Gm, \{1, q\}; \Q_2)$ is the full two-dimensional group $(\Gm \ltimes \Ga)_{\Q_2}$.
\end{enumerate}

\section{Legendre Normalization, Quasi-Periods, and Field Equivalences}\label{sec:legendre}

Fix a non-CM point $\tau \in \HH$ and set $q := e^{2\pi i \tau}$ and $\theta := 2\pi i$. Since $\tau$ is not imaginary quadratic, $\tau$ is not $\SL_2(\Z)$-equivalent to $i$ or $e^{2\pi i/3}$; hence $j(\tau) \notin \{0, 1728\}$, so $E_4(\tau) \neq 0$, $E_6(\tau) \neq 0$, and $E_4(\tau)^3 - E_6(\tau)^2 = 1728\Delta(\tau) \neq 0$.

Choose a Legendre parameter $\lambda \in \C \setminus \{0, 1\}$ satisfying
\begin{equation}\label{eq:j-lambda}
j(\tau) = 256 \frac{(\lambda^2 - \lambda + 1)^3}{\lambda^2 (1 - \lambda)^2}.
\end{equation}
Under the change of variables $X = x + \frac{\lambda+1}{3}$ and $Y = \frac{1}{2}y$, the Legendre curve $Y^2 = X(X-1)(X-\lambda)$ transforms into the short Weierstrass model over $\Q(\lambda)$,
\begin{equation}\label{eq:weierstrass-lambda}
E_\lambda : y^2 = 4x^3 - g_2(\lambda) x - g_3(\lambda),
\end{equation}
with invariants and discriminant
\begin{equation}\label{eq:g2-g3-lambda}
\begin{aligned}
g_2(\lambda) &= \frac{4}{3}(\lambda^2 - \lambda + 1), \qquad
g_3(\lambda) = \frac{4}{27}(2\lambda - 1)(\lambda + 1)(\lambda - 2), \\
\Delta(\lambda) &= g_2(\lambda)^3 - 27 g_3(\lambda)^2 = 16\lambda^2(1 - \lambda)^2.
\end{aligned}
\end{equation}
Because $j(\tau) \notin \{0, 1728\}$, we have $\lambda \notin \{0, 1, -1, \frac{1}{2}, 2, e^{\pm \pi i/3}\}$, and therefore $g_2(\lambda) \neq 0$, $g_3(\lambda) \neq 0$, and $\Delta(\lambda) \neq 0$.

Let $\Lambda_\lambda = \Z\omega_1 + \Z\omega_2 \subset \C$ be the period lattice of $E_\lambda$ for the invariant differential $\frac{dx}{y}$, with oriented Betti basis $(\gamma_1, \gamma_2)$ of $H_1(E_\lambda(\C), \Z)$ satisfying $\omega_2/\omega_1 = \tau \in \HH$. Let $\eta_j = 2\zeta_{\Lambda_\lambda}(\omega_j/2) = -\int_{\gamma_j} x\frac{dx}{y}$ ($j = 1, 2$) be the classical Weierstrass quasi-periods (since $d\zeta_{\Lambda_\lambda}(z) = -\wp_{\Lambda_\lambda}(z)\,dz = -x\frac{dx}{y}$). As $\Impart(\omega_2/\omega_1) > 0$, Legendre's relation reads
\begin{equation}\label{eq:legendre-rel}
\eta_1 \omega_2 - \eta_2 \omega_1 = 2\pi i = \theta.
\end{equation}
In the Betti basis $(\gamma_1, \gamma_2)$ of $H_1(E_\lambda, \Q)$ and the algebraic de Rham basis $\bigl(\frac{dx}{y}, x\frac{dx}{y}\bigr)$ of $H^1_{\dR}(E_\lambda)$, the Betti-to-de Rham comparison matrix is
\begin{equation}\label{eq:period-matrix}
P_{E_\lambda}
= \begin{pmatrix} \int_{\gamma_1} \frac{dx}{y} & \int_{\gamma_2} \frac{dx}{y} \\[4pt] \int_{\gamma_1} x\frac{dx}{y} & \int_{\gamma_2} x\frac{dx}{y} \end{pmatrix}
= \begin{pmatrix} \omega_1 & \omega_2 \\[2pt] -\eta_1 & -\eta_2 \end{pmatrix},
\qquad \det P_{E_\lambda} = \eta_1\omega_2 - \eta_2\omega_1 = \theta.
\end{equation}

The next lemma translates the three formulations in Theorem~\ref{thm:main} into the period field of $E_\lambda$ and collects the exact Eisenstein--Weierstrass identities used throughout the paper.

\begin{lemma}[Exact field and derivative equivalences]\label{lem:field-equiv}
\leavevmode
\begin{enumerate}
\item \emph{(Eisenstein--Weierstrass identities for arbitrary oriented lattices.)} For every $\tau \in \HH$ (including CM points and $j(\tau) \in \{0, 1728\}$) and every oriented lattice $\Lambda = \Z\omega_1 + \Z\omega_2$ with $\omega_2/\omega_1 = \tau$, invariants $g_2(\Lambda), g_3(\Lambda)$, and first quasi-period $\eta_1 = 2\zeta_\Lambda(\omega_1/2)$,
\begin{equation}\label{eq:eisenstein-weierstrass}
E_2(\tau) = \frac{3\omega_1\eta_1}{\pi^2} = -12\frac{\omega_1\eta_1}{\theta^2}, \qquad
E_4(\tau) = 12 g_2(\Lambda)\left(\frac{\omega_1}{\theta}\right)^4, \qquad
E_6(\tau) = -216 g_3(\Lambda)\left(\frac{\omega_1}{\theta}\right)^6.
\end{equation}
\item \emph{(Field equality for derivatives.)} For every non-CM $\tau \in \HH$, setting $D := q\frac{d}{dq} = \theta^{-1}\frac{d}{d\tau}$, we have $Dj(\tau) = -\frac{E_6(\tau)}{E_4(\tau)} j(\tau) \neq 0$ and
\begin{equation}\label{eq:field-deriv}
\Qbar\bigl(\pi,\; E_2(\tau),\; E_4(\tau),\; E_6(\tau)\bigr)
= \Qbar\bigl(\pi,\; j(\tau),\; j'(\tau),\; j''(\tau)\bigr).
\end{equation}
\item \emph{(Identical algebraic closures.)} For every non-CM $\tau \in \HH$ and Legendre model $E_\lambda$ as above, the three fields
\begin{align*}
F_1 &:= \Qbar\bigl(\lambda,\; q,\; \omega_1,\; \omega_2,\; \eta_1,\; \eta_2\bigr), \\
F_2 &:= \Qbar\bigl(q,\; \tau,\; \pi,\; E_2(\tau),\; E_4(\tau),\; E_6(\tau)\bigr), \\
F_3 &:= \Qbar\bigl(q,\; \tau,\; \pi,\; j(\tau),\; j'(\tau),\; j''(\tau)\bigr)
\end{align*}
have the same algebraic closure in $\C$, and hence the same transcendence degree over $\Qbar$. The same holds if $E_\lambda$ is replaced by any short Weierstrass model $y^2 = 4x^3 - g_2 x - g_3$ with $j = j(\tau)$ and $g_2, g_3$ algebraic over $\Q(j(\tau))$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) For the normalized lattice $\Lambda_\tau = \Z + \Z\tau$, standard Fourier expansions give $g_2(\Lambda_\tau) = 120\zeta(4)E_4(\tau) = \frac{1}{12}\theta^4 E_4(\tau)$, $g_3(\Lambda_\tau) = 280\zeta(6)E_6(\tau) = -\frac{1}{216}\theta^6 E_6(\tau)$, and $\eta_1(\Lambda_\tau) = 2\zeta(2)E_2(\tau) = \frac{\pi^2}{3}E_2(\tau) = -\frac{1}{12}\theta^2 E_2(\tau)$. Homogeneity under $\Lambda = \omega_1\Lambda_\tau$ gives $g_2(\Lambda) = \omega_1^{-4}g_2(\Lambda_\tau)$, $g_3(\Lambda) = \omega_1^{-6}g_3(\Lambda_\tau)$, and $\eta_1 = \omega_1^{-1}\eta_1(\Lambda_\tau)$, yielding~\eqref{eq:eisenstein-weierstrass} for every oriented lattice.

(2) By Ramanujan's differential identities $DE_2 = \frac{1}{12}(E_2^2 - E_4)$, $DE_4 = \frac{1}{3}(E_2 E_4 - E_6)$, and $DE_6 = \frac{1}{2}(E_2 E_6 - E_4^2)$, differentiating $j = 1728 E_4^3 / (E_4^3 - E_6^2)$ yields
\[
Dj = 1728\frac{E_4^2 E_6(2E_4 DE_6 - 3E_6 DE_4)}{(E_4^3 - E_6^2)^2} = -1728\frac{E_4^2 E_6}{E_4^3 - E_6^2} = -\frac{E_6}{E_4} j \neq 0.
\]
Differentiating once more gives
\[
D^2 j = j\left(\frac{E_6^2}{E_4^2} - \frac{E_4 DE_6 - E_6 DE_4}{E_4^2}\right) = \frac{1}{6} E_2\, Dj + \frac{1}{2} j E_4 + \frac{2}{3}\frac{(Dj)^2}{j}.
\]
From $1 - \frac{1728}{j} = \frac{E_6^2}{E_4^3} = \frac{(Dj)^2}{j^2 E_4}$, we find $E_4 = \frac{(Dj)^2}{j(j - 1728)}$, and substituting this into the previous display yields
\begin{equation}\label{eq:D2j}
D^2 j = \frac{1}{6} E_2\, Dj + \frac{7j - 6912}{6j(j - 1728)}(Dj)^2.
\end{equation}
Since $j' = \theta Dj$ and $j'' = \theta^2 D^2 j$, we have $\Qbar(\pi, j, j', j'') \subseteq \Qbar(\pi, E_2, E_4, E_6)$. Conversely, since $j(\tau) \notin \{0, 1728\}$ and $Dj(\tau) \neq 0$, solving the preceding relations expresses $E_4(\tau), E_6(\tau), E_2(\tau)$ rationally over $\Q$ in $j(\tau), Dj(\tau), D^2 j(\tau)$:
\begin{align*}
E_4(\tau) &= \frac{(Dj(\tau))^2}{j(\tau)(j(\tau) - 1728)}, \qquad
E_6(\tau) = -\frac{Dj(\tau)}{j(\tau)} E_4(\tau), \\
E_2(\tau) &= \frac{6}{Dj(\tau)}\left(D^2 j(\tau) - \frac{7j(\tau) - 6912}{6j(\tau)(j(\tau) - 1728)}(Dj(\tau))^2\right).
\end{align*}
Hence all three lie in $\Qbar(\pi, j(\tau), j'(\tau), j''(\tau))$, proving~\eqref{eq:field-deriv}.

(3) Part~(2) gives $F_2 = F_3$, and part~(1) with $\tau = \omega_2/\omega_1$ and $\theta = \eta_1\omega_2 - \eta_2\omega_1$ gives $F_2 \subseteq F_1$. Conversely, $\lambda$ is algebraic of degree at most $6$ over $\Q(j(\tau)) \subset F_2$ by~\eqref{eq:j-lambda}; since $g_2(\lambda) \neq 0$,~\eqref{eq:eisenstein-weierstrass} gives $\omega_1^4 = \theta^4 E_4(\tau)/(12 g_2(\lambda)) \in F_2(\lambda)^\times$, so $\omega_1$ is algebraic over $F_2$. Then $\omega_2 = \tau\omega_1$, $\eta_1 = \pi^2 E_2(\tau)/(3\omega_1)$, and $\eta_2 = (\eta_1\omega_2 - \theta)/\omega_1$ all lie in $F_2(\lambda, \omega_1)$, so $\overline{F_1} = \overline{F_2} = \overline{F_3}$. Finally, any other short Weierstrass model with $j = j(\tau)$ and $g_2, g_3$ algebraic over $\Q(j(\tau))$ differs from $E_\lambda$ by a homothety $\Lambda = \alpha \Lambda_\lambda$ with $\alpha^4 = g_2(\lambda)/g_2$ algebraic over $\Q(j(\tau))$, leaving the algebraic closure unchanged.
\end{proof}

\begin{remark}[Model normalization]\label{rem:normalization}
When $g_2$ and $g_3$ are adjoined, the lower bound $\trdeg_{\Qbar}\Qbar(g_2\cbr g_3\cbr q\cbr \omega_1\cbr \omega_2\cbr \eta_1\cbr \eta_2) \ge 5$ holds for every complex lattice with non-CM period ratio $\tau$, since the scaling factor $\alpha$ relating $\Lambda$ to $\Lambda_\lambda$ is algebraic over $\Q(g_2\cbr g_3\cbr \lambda)$. This confirms the one-nome specialization of Bertolin's elliptico-toric conjecture~\cite[\S1]{Ber02}, \cite[Conjecture~4.1, eq.~(4.7)]{BW25} for every scaling. Dropping $g_2, g_3$ for an arbitrary lattice rescaling can decrease the transcendence degree from $5$ to $4$ (the analytic-lattice normalization subtlety noted in~\cite[\S13]{Seb26} regarding~\cite[p.~196]{Dia00}), as occurs at $\Lambda_\rho = \Z + \Z\rho$ for a zero $\rho$ of $E_2$; see Corollaries~\ref{cor:eterovic-nesterenko-sebbar}(3) and~\ref{cor:e2-zeros}(2).
\end{remark}

\section{Proof of Theorem~\texorpdfstring{\ref{thm:main}}{1.1}}\label{sec:proof}

By Lemma~\ref{lem:field-equiv}(3), it suffices to prove $\trdeg_{\Qbar} F_1 \ge 5$, where $F_1 = \Qbar(\lambda, q, \omega_1, \omega_2, \eta_1, \eta_2)$. Figure~\ref{fig:architecture} summarizes the fixed-group monodromy surjection and mean-jet-order contradiction established in this section.

\begin{figure}[ht]
\centering
\resizebox{\textwidth}{!}{\begin{tikzpicture}[
    >=Latex,
    font=\small,
    pbox/.style={rectangle, rounded corners=3pt, draw=black!65, fill=black!3,
      line width=0.75pt, inner sep=4.5pt, font=\scriptsize},
    gbox/.style={rectangle, rounded corners=3pt, draw=green!30!black, fill=green!12!teal!10,
      line width=0.95pt, inner sep=4.8pt, font=\scriptsize},
    rbox/.style={rectangle, rounded corners=3pt, draw=red!55!black, fill=red!10,
      line width=0.85pt, inner sep=4.5pt, font=\scriptsize}
]

\node[anchor=west, font=\bfseries\footnotesize] (tA) at (0.00, 6.72)
  {(a) Fixed 5D group $H = \mathrm{GL}_2 \ltimes_{\det} \mathbb{G}_a$ ($I_d = 0$)};

\node[rbox, text width=7.65cm, align=flush center, anchor=north] (c2a) at (4.00, 6.38)
  {\textbf{Case 2A} ($\lambda, q \in \overline{\mathbb{Q}}$): Serre~\cite{Ser72} + OpenAI~\cite[Lem.\,3.1]{OAI-Sch26}\\[1pt]
   $\Longrightarrow \dim G_2 = 5$ vs.\ $\operatorname{trdeg}\le 4$ (OpenAI~\cite[Thm.\,7.3]{OAI-Mon26})\\[1pt]
   $\Longrightarrow$ \textcolor{red!65!black}{\textbf{Ruled out}}};

\node[pbox, text width=3.54cm, align=flush center, minimum height=3.32cm, below=0.30cm of c2a.south west, anchor=north west] (pr1)
  {\textbf{Elliptic $\mathrm{pr}_1(G_{2,k})$}\\[2pt]
   \emph{Case 1} ($\lambda\notin\overline{\mathbb{Q}}$):\\
   Legendre $\Gamma(2)$, $U_0,U_1$\\
   (Stix~\cite{Sti15}) + cyclotomic $\det$\\[2pt]
   \emph{Case 2B} ($\lambda\in\overline{\mathbb{Q}}$):\\
   Serre~\cite{Ser72}\\[2pt]
   $\Longrightarrow \mathrm{pr}_1(G_{2,k}) = \mathrm{GL}_{2,\mathbb{Q}_2}$};

\node[pbox, text width=3.54cm, align=flush center, minimum height=3.32cm, below=0.30cm of c2a.south east, anchor=north east] (pr2)
  {\textbf{Kummer $\mathrm{pr}_2(G_{2,k})$}\\[2pt]
   $0 < |q(x)| < 1$\\[1pt]
   $\Rightarrow q \notin \mu_\infty(K_k(Z_k))$ ($k\gg 0$)\\[2pt]
   OpenAI~\cite[Lem.\,3.1]{OAI-Sch26}\\
   (one-unit Kummer):\\[2pt]
   $\Longrightarrow \mathrm{pr}_2(G_{2,k}) = (\mathbb{G}_m \ltimes \mathbb{G}_a)_{\mathbb{Q}_2}$};

\node[gbox, text width=7.65cm, align=flush center, below=0.38cm of pr1.south west, anchor=north west] (lem)
  {\textbf{Algebraic Surjection Lemma}\\
   ($\mathrm{SL}_2$ perfect, $\mathbb{G}_m\ltimes\mathbb{G}_a$ non-abelian):\\[1pt]
   $G_{2,k} = H_{\mathbb{Q}_2}$ at \textbf{every} large scale $k$\\
   (same fixed group for all $k\gg 0$)};

\node[gbox, text width=7.65cm, align=flush center, fill=green!18!teal!16, below=0.34cm of lem.south west, anchor=north west] (ad)
  {$A_d = \operatorname{Sym}^d\bigl(H^1(E_\lambda)^{\oplus 2} \oplus H^1(\mathbb{G}_m,\{1,q\})\bigr)$\\[1pt]
   $I_d = 0$,\quad $N_d = \binom{d+5}{5}$,\quad $a^* = 2d$};

\draw[->, thick, black!70] (pr1.south) -- (pr1.south |- lem.north);
\draw[->, thick, black!70] (pr2.south) -- (pr2.south |- lem.north);
\draw[->, thick, green!30!black] (lem.south) -- (ad.north);

\begin{scope}[shift={(9.45, 0.85)}]
  \node[anchor=west, font=\bfseries\footnotesize] at (-0.42, 5.87)
    {(b) Mean jet order $h(F'_{p_k})/N_d$ if $\dim W \le 4$};

  \begin{scope}
    \clip (0.0, 0.0) rectangle (6.05, 5.30);

    \fill[red!13] (0.0, 0.0) -- (6.05, 3.388) -- (6.05, 5.30) -- (0.0, 5.30) -- cycle;

    \fill[black!4] (0.0, 0.0) -- (6.05, 0.0) -- (6.05, 3.388) -- cycle;

    \fill[red!42, postaction={pattern=north west lines, pattern color=red!45!black!45}]
      (3.00, 1.68) -- (6.05, 4.608) -- (6.05, 3.388) -- cycle;

    \draw[red!65!black, line width=1.25pt] (0.0, 0.0) -- (6.05, 3.388);

    \draw[green!28!black, line width=1.45pt] (1.25, 0.0) -- (6.05, 4.608);

    \draw[black!70, densely dashed, line width=0.85pt] (3.00, 0.0) -- (3.00, 1.68);

    \filldraw[fill=white, draw=black, line width=1.0pt] (3.00, 1.68) circle (2.8pt);
  \end{scope}

  \draw[thick, ->] (0.0, 0.0) -- (6.18, 0.0) node[anchor=north east, font=\scriptsize] {degree $d$};
  \draw[thick, ->] (0.0, 0.0) -- (0.0, 5.42);
  \node[rotate=90, anchor=south, font=\scriptsize] at (-0.28, 2.65) {Mean jet order $h(F'_{p_k})/N_d$};

  \draw[thick] (3.00, 0.08) -- (3.00, -0.09);
  \node[anchor=north, font=\scriptsize\bfseries] at (3.00, -0.10) {$d^* = \dfrac{L_0^5}{L_0 - C_0}$};

  \node[anchor=north west, font=\scriptsize, text=red!65!black, align=left] at (0.10, 5.15)
    {\textbf{Forbidden in $\limsup$} (\cite[Prop.\,7.1]{OAI-Mon26})\\[2pt]
     $\limsup \tfrac{h(F'_{p_k})}{N_d} \le C_0\,d$,\quad $C_0 = \tfrac{3-\eta_0}{\eta_0}$};

  \node[anchor=north west, font=\scriptsize\bfseries, text=green!22!black, align=left,
        text width=2.66cm, fill=white, fill opacity=0.94, text opacity=1, inner sep=2.4pt,
        rounded corners=2pt, draw=green!35!black!65, very thin]
    at (0.12, 3.88) {Hockey-stick ($\dim W \le 4$):\\[-1pt]$\ge L_0 d - L_0^5$\\[-1pt]{\normalfont\scriptsize ($L_0 > C_0$)}};
  \draw[->, thick, green!28!black] (2.94, 3.32) -- (4.65, 3.26);

  \node[anchor=south east, font=\scriptsize\bfseries, text=red!65!black, align=flush center,
        text width=2.50cm, fill=white, fill opacity=0.96, text opacity=1, inner sep=2.6pt,
        rounded corners=2pt, draw=red!55!black, thin]
    at (5.98, 0.24) {\textbf{Contradiction}\\($d > d^*$)\\[-1pt]$\Longrightarrow \dim W \ge 5$};
  \draw[->, thick, red!65!black] (5.12, 1.38) -- (5.32, 3.45);
\end{scope}
\end{tikzpicture}}
\caption{Fixed-group proof mechanism for Theorem~\ref{thm:main}. Panel~(a) shows how Case~2A is eliminated directly while Cases~1 and~2B force full $2$-adic monodromy $G_{2,k} = H_{\Q_2}$ at every large scale $k$ without moving subgroups. Panel~(b) shows the resulting mean-jet-order contradiction for $d > d^* = L_0^5/(L_0 - C_0)$, where $C_0 := (3-\eta_0)/\eta_0$, under $\dim W \le 4$.}
\label{fig:architecture}
\end{figure}

\subsection{Smooth affine locus and unrestricted polynomial systems \texorpdfstring{$A_d$}{Ad}}\label{subsec:locus}

Set $x := (\lambda\cbr q\cbr \omega_1\cbr \omega_2\cbr -\eta_1\cbr -\eta_2) \in \C^6$, and let $W/K_0$ be a smooth affine open subset of the $\Qbar$-Zariski closure of $x$ in $\mathbb{A}^6$, descending to a fixed number field $K_0 \subset \C$ containing $i$ and enlarged so that $K_0$ contains $\lambda$ if $\lambda \in \Qbar$ and $q$ if $q \in \Qbar$. Then $W$ is geometrically irreducible over $K_0$, $x$ is generic on $W$ over $\Qbar$, and $d_W := \dim W = \trdeg_{\Qbar} F_1$. By slight abuse of notation, write $(\lambda\cbr q\cbr W_1\cbr W_2\cbr N_1\cbr N_2)$ for the coordinate functions on $W$ evaluating to $x$ at $x$. Shrinking $W$ once over $K_0$ (preserving $x \in W(\C)$ by genericity, strictly before selecting any exponents in Section~\ref{subsec:mean-order}), we fix \'etale coordinates $(u_1, \dots, u_{d_W})$ on $W$ over $K_0$ and require throughout $W$ that:
\begin{itemize}
\item $\lambda \notin \{0, 1\}$, so the Legendre family $E_\lambda \to W$ is smooth projective;
\item $q \notin \{0, 1\}$, so $\{1, q\} \subset \Gm$ is a smooth relative divisor over $W$ (valid at $x$ since $0 < |q(x)| = e^{-2\pi\Impart\tau} < 1$);
\item $W_1 \neq 0$ and $t := W_1 N_2 - W_2 N_1 \neq 0$ (valid at $x$ since $\omega_1 \neq 0$ and $t(x) = \det P_{E_\lambda} = \theta \neq 0$).
\end{itemize}

Set $T := \begin{pmatrix} W_1 & W_2 \\ N_1 & N_2 \end{pmatrix}$ and $z := t \cdot (W_2/W_1) \in K_0[W]$. At $x$, we have $T(x) = P_{E_\lambda}$, $t(x) = \theta$, and $z(x) = \theta\tau$. On a simply connected analytic neighborhood $\mathcal{U} \subset W(\C)$ of $x$, mark the flat Betti local systems
\[
V_E := H_1(E_\lambda; \Q), \qquad V_{\tor} := H_1(\Gm, \{1, q\}; \Q)
\]
by continuous families of oriented bases $(\gamma_1, \gamma_2)$ of $V_E$ and $(\text{loop},\; \text{path } 1 \to q)$ of $V_{\tor}$, selecting the local analytic branch of $\log q$ on $\mathcal{U}$ normalized by $\log q(x) = \theta\tau = z(x)$. In these Betti bases and the algebraic de Rham bases $\bigl(\frac{dx}{y}, x\frac{dx}{y}\bigr)$ of $H^1_{\dR}(E_\lambda)$ and $\bigl(\frac{du}{u}, \partial\bigr)$ of $H^1_{\dR}(\Gm, \{1, q\})$ (where $\partial$ is the relative boundary $0$-cochain pairing to $0$ on the loop and $1$ on the path $1 \to q$; see~\cite[\S3.1]{OAI-Sch26}), the Betti-to-de Rham comparison matrices on $\mathcal{U}$ are
\[
c_E(w) = P_{E_{\lambda(w)}} = \begin{pmatrix} \omega_1(w) & \omega_2(w) \\ -\eta_1(w) & -\eta_2(w) \end{pmatrix}, \qquad
c_{\tor}(w) = \begin{pmatrix} \theta & \log q(w) \\ 0 & 1 \end{pmatrix},
\]
with $\det c_E(w) = \theta$ identically on $\mathcal{U}$, identifying $\bigwedge^2 V_E \cong \Q(1) \subset V_{\tor}$ compatibly across Betti, de Rham, and $2$-adic \'etale realizations.

Define the fixed five-dimensional connected $\Q$-algebraic group
\[
H := \GL_2 \ltimes_{\det} \Ga, \qquad
(a, b)(a', b') = \bigl(aa',\; b + (\det a) b'\bigr), \qquad
(a, b)^{-1} = \bigl(a^{-1},\; -(\det a)^{-1} b\bigr).
\]
An element $g = (a, b) \in H$ acts on $V_E$ by $a$ and on $V_{\tor}$ by $\begin{pmatrix} \det a & b \\ 0 & 1 \end{pmatrix}$. Bundling the comparison matrices as $c(w) := (c_E(w), \log q(w)) \in H(\C)$ and the proposed algebraic comparison as $\sigma(w) := (T(w), z(w)) \in H(\C)$ (as $t(w) = \det T(w)$), the local discrepancy map $\Phi(w) := c(w)^{-1}\sigma(w) : \mathcal{U} \to H(\C)$ is
\[
\Phi(w) = \left(P_{E_{\lambda(w)}}^{-1} T(w),\; \frac{z(w) - \log q(w)}{\theta}\right), \qquad \Phi(x) = (I_2, 0) = 1_H.
\]
For $p \in \mathcal{U}$, set $\Phi_p(w) := \Phi(p)^{-1}\Phi(w)$, so that $\Phi_p(p) = 1_H$.

For each integer $d \ge 1$, form the compatibly presented system on $W$ (in the sense of~\cite[\S8.1]{OAI-Mon26}, requiring neither duals, positive Tate twists, nor blowups):
\[
A_1 := H^1(E_\lambda)^{\oplus 2} \oplus H^1(\Gm, \{1, q\}), \qquad A_d := \Sym^d(A_1).
\]
Identifying the dual bases of $(V_E^\vee)^{\oplus 2}$ with the two columns of $a = (a_{ij})$ and the dual basis of $V_{\tor}^\vee$ with $(b, \mathbf{1})$, left translation $(L_g P)(u) := P(g^{-1}u)$ acts on $A_1$ by:
\begin{itemize}
\item $a \mapsto (a')^{-1} a$ on $H^1(E_\lambda)^{\oplus 2} = (V_E^\vee)^{\oplus 2}$ under $(a', b')^{-1}$;
\item $b \mapsto (\det a')^{-1}(b - b' \mathbf{1})$ and $\mathbf{1} \mapsto \mathbf{1}$ on $H^1(\Gm, \{1, q\}) = V_{\tor}^\vee$.
\end{itemize}
Because no separate generator for $\det a$ is adjoined to $A_1$, setting $\mathbf{1} \mapsto 1$ gives an injective evaluation map $A_d \hookrightarrow \mathcal{O}(H)$ (zero defining ideal, $I_d = 0$) identifying $A_d = \Sym^d(A_1)$ with the space of \emph{all} polynomials of total degree at most $d$ in the five algebraically independent coordinates $(a_{11}, a_{12}, a_{21}, a_{22}, b)$ on $H$, of exact dimension
\begin{equation}\label{eq:qd}
N_d := \dim_{\Q} A_d = \binom{d + 5}{5}.
\end{equation}
By Deligne~\cite[Theorem~2.3.5(ii)--(iii), \S3.2]{Del71} and~\cite[\S8.3]{Del74}, $H^1(E_\lambda)$ has pure weight $1$ and Hodge indices $\{0, 1\}$, while $H^1(\Gm, \{1, q\})$ sits in $0 \to \Q(0) \to H^1(\Gm, \{1, q\}) \to \Q(-1) \to 0$ with weights $\{0, 2\}$ and Hodge indices $\{0, 1\}$. Consequently, all weights of $A_d$ lie in $[0, 2d]$ and all Hodge indices lie in $[0, d]$, so we may take $a^* := 2d$ in~\cite[Proposition~7.1]{OAI-Mon26}, and $Y = (A_d^\vee)^\vee = A_d$ already has nonnegative Hodge indices with no Tate twist needed in~\cite[Theorem~6.1]{OAI-Mon26}.\footnote{Equivalently, $\bigwedge^{N_d - 1} A_d \cong A_d^\vee \otimes \det A_d$ realizes the orbit space directly as an effective tensor subquotient inside~\cite[\S8.1]{OAI-Mon26}, where $\det A_d$ is a Tate line and every $\Gamma$-translate acquires only a $2$-adic unit scalar, leaving the orbit module, saturation, index, and rational height unchanged.} Equip $A_d$ with its saturated integral monomial lattice $\Lambda_{A_d} = \Sym^d(\Lambda_{A_1})$ and $A_d^\vee$ with the dual lattice (\cite[\S3.3]{OAI-Sch26}), and let $e_0 \in \Lambda_{A_d}^\vee$ be the integral Betti covector given by evaluation at $1_H = (I_2, 0)$ (evaluating each basis monomial to $0$ or $1$), so that $(e_0 \circ L_g)(P) = P(g^{-1})$ for all $g \in H$.

\subsection{Surjection criterion and full \texorpdfstring{$2$}{2}-adic monodromy}\label{subsec:monodromy}

To show that the $2$-adic arithmetic monodromy fills the entire five-dimensional group $H$, we first isolate an elementary group-theoretic surjection criterion.

\begin{lemma}[Surjection criterion for $\GL_2 \ltimes_{\det} \Ga$]\label{lem:surjection}
Let $F$ be a field of characteristic $0$, and let $G \subseteq (\GL_2 \ltimes_{\det} \Ga)_F$ be a Zariski-closed subgroup such that:
\begin{enumerate}
\item the projection $\pr_1 : G \to \GL_{2,F}$, $(a, b) \mapsto a$, is surjective; and
\item the projection $\pr_2 : G \to (\Gm \ltimes \Ga)_F$, $(a, b) \mapsto (\det a, b)$, is surjective.
\end{enumerate}
Then $G = (\GL_2 \ltimes_{\det} \Ga)_F$.
\end{lemma}

\begin{proof}
Let $N := G \cap (\{I_2\} \times \Ga) = \ker(\pr_1)$. Since $\Ga$ is one-dimensional and $\operatorname{char} F = 0$, the only Zariski-closed subgroups of $\{I_2\} \times \Ga$ are $\{1\}$ and $\{I_2\} \times \Ga$. Suppose for contradiction that $N = \{1\}$. Then $\pr_1 : G \xrightarrow{\sim} \GL_{2,F}$ is an isomorphism of algebraic groups, giving a surjective homomorphism $\psi := \pr_2 \circ \pr_1^{-1} : \GL_{2,F} \twoheadrightarrow (\Gm \ltimes \Ga)_F$. Its restriction to the derived subgroup $\SL_{2,F} = [\GL_{2,F}, \GL_{2,F}]$ lands in $[(\Gm \ltimes \Ga)_F, (\Gm \ltimes \Ga)_F] = \{1\} \times \Ga$, which is abelian. Because $\SL_{2,F}$ is perfect ($[\SL_{2,F}, \SL_{2,F}] = \SL_{2,F}$), we obtain $\psi(\SL_{2,F}) = \{1\}$. Thus $\psi$ factors through the abelian quotient $\GL_{2,F}/\SL_{2,F} \cong \Gm$, contradicting that $(\Gm \ltimes \Ga)_F$ is non-abelian. Hence $N = \{I_2\} \times \Ga$, so $\dim G = 5$ and $G = (\GL_2 \ltimes_{\det} \Ga)_F$.
\end{proof}

We now divide into exhaustive cases according to the algebraicity of $\lambda$ and $q$: \textbf{Case~1} ($\lambda \notin \Qbar$), \textbf{Case~2A} ($\lambda \in \Qbar$ and $q \in \Qbar$), and \textbf{Case~2B} ($\lambda \in \Qbar$ and $q \notin \Qbar$). We eliminate Case~2A directly before treating Cases~1 and~2B together.

\medskip\noindent\textbf{Case 2A ($\lambda \in \Qbar$ and $q \in \Qbar$).}
Both the non-CM elliptic curve $E_\lambda$ and the unit $q \in \Qbar^\times$ ($0 < |q| < 1$) are defined over the number field $K_0 \subset \C$. Let $G_2 \subseteq H_{\Q_2}$ be the Zariski closure of the image of $\Gal(\overline{K_0}/K_0)$ on $(V_E \oplus V_{\tor}) \otimes \Q_2$. Since $E_\lambda/K_0$ is non-CM, Serre's open image theorem~\cite[\S4.4, Th\'eor\`eme~3]{Ser72} shows that the $2$-adic Galois image on $H_1(E_\lambda, \Z_2)$ is open in $\GL_2(\Z_2)$, so $\pr_1(G_2) = \GL_{2,\Q_2}$. Since $0 < |q| < 1$, $q$ is not a root of unity, so~\cite[Lemma~3.1]{OAI-Sch26} over $\Spec K_0$ gives $\pr_2(G_2) = (\Gm \ltimes \Ga)_{\Q_2}$. By Lemma~\ref{lem:surjection}, $G_2 = H_{\Q_2}$, which is connected of dimension $5$. Passing to the dual cohomological system $\mathcal{V} = H^1(E_\lambda) \oplus H^1(\Gm, \{1, q\})$ over $\Spec K_0$---which lies directly in~\cite[\S8.1]{OAI-Mon26}, has dual monodromy group $G_2^\vee \cong H_{\Q_2}$, and has comparison matrix $c_{\mathcal{V}} = (c_E^{-t}, c_{\tor}^{-t})$ generating the identical field $\Qbar(\omega_1, \omega_2, \eta_1, \eta_2, \theta, \log q)$ since $\det c_E = \det c_{\tor} = \theta$---Theorem~7.3 of~\cite{OAI-Mon26} gives
\[
\trdeg_{\Qbar} \Qbar\bigl(\omega_1,\; \omega_2,\; \eta_1,\; \eta_2,\; \theta,\; \log q\bigr) \ge \dim G_2^\vee = 5.
\]
However, $\theta = \eta_1\omega_2 - \eta_2\omega_1$ and $\log q = \theta(\omega_2/\omega_1)$ both lie in $\Qbar(\omega_1, \omega_2, \eta_1, \eta_2)$, whose transcendence degree is at most $4$, a contradiction. Thus Case~2A cannot occur. (In particular, this gives a six-line deduction of the non-CM case of the Mahler--Manin theorem~\cite{BDGP96} from Serre's open image theorem,~\cite[Lemma~3.1]{OAI-Sch26}, and~\cite[Theorem~7.3]{OAI-Mon26}.)

\medskip\noindent\textbf{Cases 1 and 2B (distinguished transcendental coordinate $f \in \{\lambda, q\}$).}
Set $f := \lambda$ in \textbf{Case~1} ($\lambda \notin \Qbar$) and $f := q$ in \textbf{Case~2B} ($\lambda \in \Qbar$ non-CM, $q \notin \Qbar$). Assume for contradiction that $d_W = \dim W \le 4$; note $d_W \ge 1$ because $f(x) \notin \Qbar$. Let $Z_k/K_k \to W$ be the sequence of smooth geometrically integral varieties over number fields $K_k \subset \C$ ($[K_k : \Q] = k^{o(1)}$, $i \in K_k$, $K_0 \subseteq K_k$) provided by~\cite[Proposition~2.1, \S\S4.1--4.2]{OAI-Mon26} for the fixed base $(W, x, f)$ with respect to the single fixed spreading of $(W, U, A_d^\vee)$ chosen in Section~\ref{subsec:mean-order} (which depends only on $W, U, A_d^\vee$ and not on $k$). Each $Z_k$ carries a fine sheet $S_k$ with $\sup_{w \in S_k} \|w - x\| = o(e^{-Ck})$ for every fixed $C > 0$, joined to its coarse sheet in the common marking $\mathcal{U}$, with $f|_{S_k}$ submersive (hence $f$ nonconstant on $Z_k$). Write $\Gamma_k \subset H(\Z_2)$ for the image of $\pi_1^{\arith}(Z_k/K_k)$ on the marked $2$-adic lattices and $G_{2,k} := \overline{\Gamma_k}^{\Zar} \subseteq H_{\Q_2}$.

\begin{proposition}[Full $2$-adic monodromy at every large scale]\label{prop:full-monodromy}
For all sufficiently large $k$, we have $G_{2,k} = H_{\Q_2}$; in particular, $G_{2,k}$ is connected of dimension $5$.
\end{proposition}

\begin{proof}
We verify the two hypotheses of Lemma~\ref{lem:surjection} for $G_{2,k}$.

\emph{(1) $\pr_1(G_{2,k}) = \GL_{2,\Q_2}$.}
Because $Z_k/K_k$ is geometrically integral, the natural homomorphism $\pi_1^{\arith}(Z_k/K_k) \twoheadrightarrow \Gal(\overline{K_k}/K_k)$ is surjective.

In Case~1 ($f = \lambda$ nonconstant on $Z_k$), choose an irreducible algebraic curve $C \subset Z_{k,\C}$ on which $\lambda$ is nonconstant; normalizing $C$ and deleting finitely many points yields a smooth connected curve mapping finite \'etale over a Zariski-open subset of $\PP^1_\C \setminus \{0, 1, \infty\}$. Since deleting finitely many points from $\PP^1_\C \setminus \{0, 1, \infty\}$ induces a surjection on topological fundamental groups, the image of $\pi_1(Z_{k,\C})$ in the monodromy of $E_\lambda \to \PP^1_\C \setminus \{0, 1, \infty\}$ has finite index. In a suitable integral basis of $H_1(E_\lambda, \Z)$, the classical Legendre $\Gamma(2)$ monodromy contains the two unipotent matrices $U_0 = \begin{pmatrix} 1 & 2 \\ 0 & 1 \end{pmatrix}$ and $U_1 = \begin{pmatrix} 1 & 0 \\ -2 & 1 \end{pmatrix}$ (see e.g.~\cite[Lemma~16]{Sti15}). Finite index places $U_0^m$ and $U_1^m$ in the geometric monodromy on $Z_{k,\C}$ for some integer $m \ge 1$. Over $\Q_2$, the cyclic subgroups $\langle U_0^m \rangle$ and $\langle U_1^m \rangle$ are Zariski-dense in their one-parameter unipotent root subgroups, whose Lie generators and bracket span $\mathfrak{sl}_{2,\Q_2}$; hence $\SL_{2,\Q_2} \subseteq \pr_1(G_{2,k})$. Because $K_k$ is a number field and $\pi_1^{\arith}(Z_k/K_k) \twoheadrightarrow \Gal(\overline{K_k}/K_k)$, the arithmetic cyclotomic determinant $\det(\Gamma_k) \subseteq \Z_2^\times$ is infinite, forcing $\pr_1(G_{2,k}) = \GL_{2,\Q_2}$.

In Case~2B ($\lambda \in \Qbar$ fixed non-CM), since $K_k$ is a number field containing $K_0$, Serre's open image theorem~\cite[\S4.4, Th\'eor\`eme~3]{Ser72} implies that the image of $\Gal(\overline{K_k}/K_k)$ on $H_1(E_\lambda, \Z_2)$ is open in $\GL_2(\Z_2)$, hence Zariski-dense in $\GL_{2,\Q_2}$. Surjectivity of $\pi_1^{\arith}(Z_k/K_k) \twoheadrightarrow \Gal(\overline{K_k}/K_k)$ again gives $\pr_1(G_{2,k}) = \GL_{2,\Q_2}$.

\emph{(2) $\pr_2(G_{2,k}) = (\Gm \ltimes \Ga)_{\Q_2}$.}
In both cases, $q$ is not a root of unity in $K_k(Z_k)^\times$ for all sufficiently large $k$: if $q^N = 1$ in $K_k(Z_k)$ for some $N \ge 1$, then $|q(w)| = 1$ for every $w \in S_k$, contradicting $\sup_{w \in S_k} |q(w) - q(x)| \to 0$ as $k \to \infty$ together with $0 < |q(x)| = e^{-2\pi\Impart\tau} < 1$. By~\cite[Lemma~3.1]{OAI-Sch26}, $\pr_2(G_{2,k}) = (\Gm \ltimes \Ga)_{\Q_2}$.

Lemma~\ref{lem:surjection} now yields $G_{2,k} = H_{\Q_2}$ for all sufficiently large $k$.
\end{proof}

\subsection{Quantifier order, fixed transverse jet filtration, and mean-order contradiction}\label{subsec:mean-order}

We now complete the proof of Theorem~\ref{thm:main}, fixing all exponents, integers, and spreadings strictly before letting $k \to \infty$.

\medskip\noindent\textbf{Step 1 (Exponents and integers on the fixed base $W$).}
Let $\gamma, \alpha_0 \in (0, 1)$ be the constants from~\cite[\S\S4.1--4.2]{OAI-Mon26} for the fixed smooth affine base $(W, x, f)$ with its fixed \'etale coordinates $(u_1, \dots, u_{d_W})$ over $K_0$; we keep $W$ fixed throughout. Choose $\alpha, \beta_-, \beta_+$ satisfying
\[
\alpha_0 < \alpha < 1, \qquad
\max\bigl\{\gamma,\; \tfrac{7}{10},\; \tfrac{1+\alpha}{2}\bigr\} < \beta_- < \beta_+ < 1.
\]
This fixes $\eta_0 = \eta_0(\beta_+) \in (0, 1)$ in~\cite[Proposition~7.1]{OAI-Mon26}, independently of rank and of $(d, n_0)$. Fix the positive integers
\[
L_0 := \left\lfloor \frac{3 - \eta_0}{\eta_0} \right\rfloor + 1 > \frac{3 - \eta_0}{\eta_0}, \qquad
d > \frac{L_0^5}{L_0 - \frac{3 - \eta_0}{\eta_0}}, \qquad
n_0 := L_0 d.
\]

\medskip\noindent\textbf{Step 2 (Enlarged fixed system $U$ and Griffiths-transverse jet filtration).}
Let $\mathcal{T}$ be the finite set of monomials $\mu$ of degree $< n_0$ in the fixed \'etale coordinates $(u_1, \dots, u_{d_W})$ (including $1$). Enlarging $A_d$ by low-degree monomial copies so that the jet map is surjective everywhere on $W$ (\cite[\S5.1]{OAI-Sch26}), form the fixed compatibly presented system
\[
U := A_d \oplus A_d^{\mathcal{T}}
\]
on $W$ with direct-sum saturated Betti lattice. Writing $v_{\dR} = L_{c(w)} v_B$ for the Betti-to-de Rham comparison on $U$ and $v_\sigma := L_{\sigma(w)}^{-1} v_{\dR}$ for coordinates in the algebraic $\sigma$-frame on $U$, define the algebraic linear functional
\[
\psi_w\bigl(P,\; (P_\mu)_{\mu \in \mathcal{T}}\bigr) := P(1_H) + \sum_{\mu \in \mathcal{T}} \mu(w)\, P_\mu(1_H).
\]
For $1 \le j \le n_0$, define $F^j(p) \subset U_{\dR, p}$ as the subspace of vectors at $p$ whose local horizontal extension (expressed in the $\sigma$-frame at $w$) paired with $\psi_w$ vanishes to order at least $j$ at $w = p$ (setting $F^j = U_{\dR}$ for $j \le 0$ and $F^j = 0$ for $j > n_0$), and write $F_{\std}^\bullet(p) := L_{\sigma(p)}^{-1} F^\bullet(p)$ for this algebraic flag in the $\sigma$-frame (so $F^\bullet(p) = L_{\sigma(p)} F_{\std}^\bullet(p)$). As in~\cite[\S5.1]{OAI-Sch26}:
\begin{itemize}
\item Because the Gauss--Manin connections on $H^1_{\dR}(E_\lambda)$ (the Picard--Fuchs connection) and $H^1_{\dR}(\Gm, \{1, q\})$, together with the section $\sigma$, are algebraic over $K_0$ on $W$, the defining rows of $F^j(p)$ (the dual covariant derivatives of $\psi_w$ through order $j - 1$) are algebraic over $K_0$.
\item A horizontal section with $\sigma$-frame coordinate $P$ at $p$ has Betti coordinate $L_{c(p)^{-1}\sigma(p)} P$, hence $\sigma$-frame coordinate $L_{\sigma(w)^{-1}c(w)c(p)^{-1}\sigma(p)} P = L_{\Phi(w)^{-1}\Phi(p)} P$ at $w$; evaluating at $1_H$ gives $P(\Phi_p(w))$ (an identity relying solely on flatness of Betti sections, hence valid verbatim for the varying family $E_\lambda \to W$).
\item Setting $P = 0$ and choosing constant $P_\mu = c_\mu \mathbf{1}^d$ (since the monomials $\mu \in \mathcal{T}$ span $\mathcal{O}_{W,p}/\mathfrak{m}_p^j$) shows that $(P, (P_\mu)) \mapsto \bigl(P \circ \Phi_p + \sum_{\mu \in \mathcal{T}} \mu\,(P_\mu \circ \Phi_p)\bigr) \bmod \mathfrak{m}_p^j$ into the truncated jet ring $\mathcal{O}_{W,p}^{\mathrm{an}}/\mathfrak{m}_p^j \cong \mathcal{O}_{W,p}/\mathfrak{m}_p^j$ is surjective everywhere on $W$; hence each $F^j$ is an algebraic subbundle of $U_{\dR}$ on $W$, and differentiating pairing identities yields Griffiths transversality $\nabla(F^j) \subseteq F^{j-1} \otimes \Omega^1_W$.
\end{itemize}

\medskip\noindent\textbf{Step 3 (Fixed chain and mean-order upper bound).}
Consider the constant rational chain $B_0 := 0 \subset B_1 := A_d \oplus 0 \subset U$ with quotient $Q := B_1/B_0 = A_d$ of rank $N_d = \binom{d+5}{5}$. Using $F_{\std}^\bullet(p)$ as the replacement active flag on $U$ (justified in~(2) below), intersecting $F_{\std}^j(p)$ with $B_{1,\C} = A_{d,\C} \oplus 0$ sets every $P_\mu = 0$ and produces the induced flag
\[
(F'_p)^j = \bigl\{P \in A_{d,\C} : P \circ \Phi_p \in \mathfrak{m}_p^j\bigr\}
= \ker\Bigl(A_{d,\C} \xrightarrow{\;\Phi_p^*\;} \mathcal{O}_{W,p}/\mathfrak{m}_p^j\Bigr) \qquad (1 \le j \le n_0).
\]
Fix once and for all the single spreading over the original base $W$ required by~\cite[Theorems~5.5 and~6.1]{OAI-Mon26} for $U$ and $A_d^\vee$ before forming $Z_k/K_k$ and $\Gamma_k$. For the finitely many indices $1 \le j \le n_0$, the algebraic intersection ranks $\dim_\C (F_{\std}^j(p) \cap B_{1,\C})$ attain their generic values on a nonempty Zariski-open subset $W^\circ \subseteq W$ containing the generic point $x$; fix a compact neighborhood $K_x \subset W^\circ(\C)$ of $x$ inside a simultaneous trivialization of $F_{\std}^\bullet$ and $F_{\std}^\bullet \cap B_1$ on $W^\circ$. Since $\sup_{w \in S_k} \|w - x\| = o(e^{-Ck})$ for every fixed $C > 0$, every sufficiently late fine sheet $S_k$ lies inside $K_x$. We verify all three hypotheses of~\cite[Proposition~7.1]{OAI-Mon26} (cf.~\cite[\S6.1]{OAI-Sch26}):

\begin{enumerate}
\item \emph{Chain and weights:} $B_0 = 0 \subset B_1 = A_d \oplus 0$ is fixed, integral (height $O(1)$), $\Gamma_k$-stable, and a sub-MHS at every point of $W$, with quotient $Q = A_d$ of rank $N_d = \binom{d+5}{5}$ and weights and Hodge indices bounded by $a^* = 2d$.
\item \emph{Active and dormant frames:} In Betti coordinates, the pullback active flag $L_{c(p)}^{-1} F^\bullet(p) = L_{\Phi(p)} F_{\std}^\bullet(p)$ differs from the algebraic $\sigma$-frame flag $F_{\std}^\bullet(p)$ by $O(\|p - x\|) = o(e^{-Ck})$ uniformly on $S_k$ for every fixed $C > 0$ (since $\Phi(x) = 1_H$). On $K_x \subset W^\circ(\C)$, the fixed algebraic subbundles $F_{\std}^\bullet(p)$ and $B_1 \subset U$ admit a simultaneously adapted frame on all of $U$ whose matrix and inverse are bounded by $O(1) \le \exp(O(k^\gamma))$. On the dormant side,~\cite[\S5.2b, p.~31]{OAI-Mon26} constructs uniformly bounded Hodge frames via Deligne's functorial splitting $I^{p,q}$.
\item \emph{Orbit spanning and packets:} The integral covector $e_0 \in \Lambda_{A_d}^\vee$ kills $(F'_p)^1 = \{P \in A_{d,\C} : P(1_H) = 0\}$ everywhere on $W$. By Proposition~\ref{prop:full-monodromy}, $G_{2,k} = H_{\Q_2}$ for all large $k$. Because $(e_0 \circ L_g)(P) = P(g^{-1})$ and $\Gamma_k^{-1}$ is Zariski-dense in $H$, any $P \in A_d \otimes \Q_2$ killed by $\langle \Gamma_k e_0 \rangle_{\Q_2}$ vanishes identically on $H$, forcing $P = 0$ (since $I_d = 0$). Hence $\langle \Gamma_k e_0 \rangle_{\Q_2} = A_d^\vee \otimes \Q_2$. Applying~\cite[Theorem~6.1]{OAI-Mon26} to $A_d^\vee$ with $e_0$ yields
\[
\bigl[\Lambda_{A_d}^\vee \otimes \Z_2 : \langle \Gamma_k e_0 \rangle_{\Z_2}\bigr] \le k^{o(1)}.
\]
By Nakayama's lemma modulo $2$, choose $N_d$ translates $e_0 \circ L_{g_i}$ ($g_i \in \Gamma_k$, $1 \le i \le N_d$) generating $\langle \Gamma_k e_0 \rangle_{\Z_2}$. Fix $\varepsilon > 0$ with $\varepsilon (\rk U)^2 < \alpha - \alpha_0$ and set $m := \lfloor \varepsilon \log_2 k \rfloor$. The connected finite \'etale cover of $Z_k$ corresponding to the $\Gamma_k$-orbit of a marked lattice basis of $U$ modulo $2^m$ has degree $M_k \le 2^{m(\rk U)^2} \le k^{\varepsilon(\rk U)^2}$. Applying~\cite[Lemma~4.2]{OAI-Mon26} on the fine sheet produces one closed point with $N_d + 1$ packets (for the original marking and $N_d$ lifts realizing coset representatives $\tilde{g}_i \in \Gamma_k$ with $\tilde{g}_i \equiv g_i \pmod{2^m}$) satisfying $(1 + h_{\mathrm{pkt}} + \log k)/\delta \le M_k k^{\alpha_0} \le k^\alpha$. Since $[\Lambda_{A_d}^\vee \otimes \Z_2 : \langle \Gamma_k e_0 \rangle_{\Z_2}] \le k^{o(1)} < 2^{m-1}$ for all sufficiently large $k$ (as $2^m \ge \frac{1}{2}k^\varepsilon$), Nakayama's lemma implies $\langle e_0 \circ L_{\tilde{g}_i} \rangle_{\Z_2} = \langle \Gamma_k e_0 \rangle_{\Z_2}$, preserving the subpower index bound.
\end{enumerate}

Therefore,~\cite[Proposition~7.1]{OAI-Mon26} (with $a^* = 2d$) provides points $p_k \in S_k$ satisfying
\begin{equation}\label{eq:mean-upper}
\limsup_{k \to \infty} \frac{h(F'_{p_k})}{N_d} \le \frac{3 - \eta_0}{2\eta_0} \cdot 2d = \frac{3 - \eta_0}{\eta_0}\, d.
\end{equation}

\medskip\noindent\textbf{Step 4 (Exact hockey-stick lower bound and contradiction).}
Since $d_W = \dim W \le 4$, at every $p \in W(\C)$ and every $1 \le j \le n_0$, the kernel $(F'_p)^j = \ker(A_{d,\C} \to \mathcal{O}_{W,p}/\mathfrak{m}_p^j)$ has codimension at most
\[
\dim_{\C}\bigl(\mathcal{O}_{W,p}/\mathfrak{m}_p^j\bigr) = \binom{j - 1 + d_W}{d_W} \le \binom{j + 3}{4}.
\]
Summing over $1 \le j \le n_0 = L_0 d$ and applying the hockey-stick identity $\sum_{j=1}^{n_0} \binom{j+3}{4} = \binom{n_0 + 4}{5}$ gives
\[
h(F'_p) = \sum_{j=1}^{n_0} \dim_{\C} (F'_p)^j \ge n_0 N_d - \sum_{j=1}^{n_0} \binom{j + 3}{4} = L_0 d\, N_d - \binom{L_0 d + 4}{5}.
\]
Since $L_0 \ge 1$ and $d \ge 1$, every factor obeys $L_0 d + 4 - s \le L_0(d + 5 - s)$ for $0 \le s \le 4$, whence
\[
\frac{\binom{L_0 d + 4}{5}}{\binom{d + 5}{5}} = \prod_{s=0}^{4} \frac{L_0 d + 4 - s}{d + 5 - s} \le L_0^5.
\]
Dividing by $N_d = \binom{d+5}{5}$ yields, at every $p_k \in S_k$,
\[
\frac{h(F'_{p_k})}{N_d} \ge L_0 d - L_0^5 > \frac{3 - \eta_0}{\eta_0}\, d
\]
by our choice of $d > L_0^5 / \bigl(L_0 - \frac{3 - \eta_0}{\eta_0}\bigr)$, contradicting~\eqref{eq:mean-upper}. Hence $d_W = \trdeg_{\Qbar} F_1 \ge 5$, completing the proof of Theorem~\ref{thm:main}.

\section{Five Arithmetic Consequences and Zeros of \texorpdfstring{$E_2$}{E2}}\label{sec:corollaries}

We now deduce the five arithmetic corollaries announced in Section~\ref{sec:intro}. Figure~\ref{fig:e2-zeros} depicts the geometry of the zeros of $E_2$ in $\HH$ relative to the standard fundamental domain, Ford circles, and CM points.

\begin{figure}[ht]
\centering
\resizebox{0.72\textwidth}{!}{\begin{tikzpicture}[
    >=Latex,
    font=\small,
    e2star/.style={star, star points=5, star point ratio=2.25,
      fill=green!68!lime!80!black, draw=black, line width=0.80pt, inner sep=2.25pt},
    e2starhalo/.style={star, star points=5, star point ratio=2.25,
      fill=white, draw=white, line width=1.6pt, inner sep=2.7pt},
    e2dot/.style={circle, fill=green!58!teal!88, draw=black, line width=0.55pt, inner sep=1.65pt},
    e2small/.style={circle, fill=green!58!teal!88, draw=black, line width=0.45pt, inner sep=1.1pt},
    cmdiam/.style={diamond, fill=red!68!black, draw=black, line width=0.55pt, inner sep=1.55pt}
]
\begin{scope}[scale=4.60]
  \begin{scope}
    \clip (-0.96, 0.00) rectangle (0.96, 2.28);

    \fill[black!3] (-0.96, 0.00) rectangle (0.96, 2.28);

    \fill[blue!7!white]
      (-0.5, 2.28) -- (-0.5, 0.866025)
      arc[start angle=120, end angle=60, radius=1]
      -- (0.5, 2.28) -- cycle;

    \fill[green!55!teal!28] (-0.5, 1.885) rectangle (0.5, 1.935);
    \draw[green!35!black, densely dashed, line width=0.75pt] (-0.5, 1.90986) -- (0.5, 1.90986);

    \draw[fill=green!14!white, draw=green!42!black!70, line width=0.55pt] (-1.0, 0.5) circle (0.5);
    \draw[fill=green!14!white, draw=green!42!black!70, line width=0.55pt] ( 1.0, 0.5) circle (0.5);
    \draw[fill=green!16!white, draw=green!35!black, line width=0.95pt] (0.0, 0.5) circle (0.5);
    \draw[fill=green!16!white, draw=green!35!black, line width=0.80pt] (-0.5, 0.125) circle (0.125);
    \draw[fill=green!16!white, draw=green!35!black, line width=0.80pt] ( 0.5, 0.125) circle (0.125);
    \draw[fill=green!16!white, draw=green!35!black, line width=0.65pt] (-0.33333, 0.05556) circle (0.05556);
    \draw[fill=green!16!white, draw=green!35!black, line width=0.65pt] ( 0.33333, 0.05556) circle (0.05556);
    \draw[fill=green!16!white, draw=green!35!black, line width=0.65pt] (-0.66667, 0.05556) circle (0.05556);
    \draw[fill=green!16!white, draw=green!35!black, line width=0.65pt] ( 0.66667, 0.05556) circle (0.05556);
    \draw[fill=green!16!white, draw=green!35!black, line width=0.55pt] (-0.25, 0.03125) circle (0.03125);
    \draw[fill=green!16!white, draw=green!35!black, line width=0.55pt] ( 0.25, 0.03125) circle (0.03125);
    \draw[fill=green!16!white, draw=green!35!black, line width=0.55pt] (-0.75, 0.03125) circle (0.03125);
    \draw[fill=green!16!white, draw=green!35!black, line width=0.55pt] ( 0.75, 0.03125) circle (0.03125);
    \draw[fill=green!16!white, draw=green!35!black, line width=0.45pt] (-0.20, 0.02) circle (0.02);
    \draw[fill=green!16!white, draw=green!35!black, line width=0.45pt] ( 0.20, 0.02) circle (0.02);
    \draw[fill=green!16!white, draw=green!35!black, line width=0.45pt] (-0.40, 0.02) circle (0.02);
    \draw[fill=green!16!white, draw=green!35!black, line width=0.45pt] ( 0.40, 0.02) circle (0.02);

    \draw[black!78, line width=1.05pt] (-0.5, 0.866025) -- (-0.5, 2.28);
    \draw[black!78, line width=1.05pt] ( 0.5, 0.866025) -- ( 0.5, 2.28);
    \draw[black!78, line width=1.05pt] (-0.5, 0.866025) arc[start angle=120, end angle=60, radius=1];
    \draw[black!28, dotted, line width=0.65pt] (0.0, 0.0) -- (0.0, 2.28);

    \draw[->, green!25!black, line width=1.05pt, densely dashed]
      (0.045, 0.545) .. controls (0.31, 0.96) and (0.31, 1.52) .. (0.04, 1.89);

  \end{scope}

  \draw[thick] (-0.96, 0.00) -- (0.96, 0.00);
  \draw[black!45, thin] (-0.96, 0.00) rectangle (0.96, 2.28);

  \foreach \x/\lbl in {-0.5/$-\tfrac{1}{2}$, -0.33333/$-\tfrac{1}{3}$, 0/$0$, 0.33333/$\tfrac{1}{3}$, 0.5/$\tfrac{1}{2}$} {
    \draw[thick] (\x, 0.00) -- (\x, -0.028);
    \node[anchor=north, font=\scriptsize] at (\x, -0.036) {\lbl};
  }
  \node[anchor=north, font=\footnotesize] at (0.0, -0.155) {$\operatorname{Re}\tau$};

  \foreach \y/\lbl in {0.5/$\tfrac{1}{2}$, 1.0/$1$, 1.5/$\tfrac{3}{2}$, 1.90986/$\tfrac{6}{\pi}$, 2.0/$2$} {
    \draw[thick] (-0.96, \y) -- (-0.988, \y);
    \node[anchor=east, font=\scriptsize] at (-0.996, \y) {\lbl};
  }
  \node[rotate=90, anchor=south, font=\footnotesize] at (-1.14, 1.14) {$\operatorname{Im}\tau$};

  \node[e2starhalo] at (0.0, 0.52352) {};
  \node[e2star] (rho0) at (0.0, 0.52352) {};
  \node[circle, fill=white, draw=green!28!black, line width=1.15pt, inner sep=2.0pt] (invrho0) at (0.0, 1.91014) {};

  \node[e2dot] at (-0.5, 0.13092) {};
  \node[e2dot] at ( 0.5, 0.13092) {};
  \node[e2dot] at (-0.333326, 0.058182) {};
  \node[e2dot] at ( 0.333326, 0.058182) {};
  \node[e2dot] at (-0.666674, 0.058182) {};
  \node[e2dot] at ( 0.666674, 0.058182) {};
  \node[e2small] at (-0.25000, 0.03272) {};
  \node[e2small] at ( 0.25000, 0.03272) {};
  \node[e2small] at (-0.75000, 0.03272) {};
  \node[e2small] at ( 0.75000, 0.03272) {};
  \node[e2small] at (-0.20000, 0.02094) {};
  \node[e2small] at ( 0.20000, 0.02094) {};
  \node[e2small] at (-0.40000, 0.02095) {};
  \node[e2small] at ( 0.40000, 0.02095) {};

  \node[cmdiam] at ( 0.0, 1.00000) {};
  \node[cmdiam] at (-0.5, 0.86603) {};
  \node[cmdiam] at ( 0.5, 0.86603) {};
  \node[cmdiam] at ( 0.0, 1.41421) {};
  \node[cmdiam] at ( 0.0, 1.73205) {};
  \node[cmdiam] at ( 0.0, 2.00000) {};
  \node[cmdiam] at (-0.5, 1.32288) {};
  \node[cmdiam] at ( 0.5, 1.32288) {};

  \node[font=\footnotesize\bfseries, text=blue!45!black, align=center] at (-0.27, 1.46)
    {Standard\\[-1pt]domain $\mathcal{F}$\\[-1pt]{\scriptsize (zero-free}\\[-2pt]{\scriptsize for $E_2$)}};

  \node[anchor=north east, font=\scriptsize, text=green!22!black, align=left,
        fill=white, fill opacity=0.92, text opacity=1, inner sep=1.8pt, rounded corners=2pt,
        draw=green!35!black!45, very thin]
    at (0.94, 2.25) {Fund.-domain reps $\gamma_{a/c}\rho_{a/c}$:\\[-1pt]$|\operatorname{Im} z - 6/\pi| < 2.83\times 10^{-4}$\\[-1pt]{\tiny (strip width exaggerated)}};
  \draw[->, thin, green!30!black] (0.14, 2.03) -- (0.035, 1.925);

  \node[anchor=west, font=\scriptsize, text=green!22!black, align=left,
        fill=white, fill opacity=0.90, text opacity=1, inner sep=2pt, rounded corners=2pt]
    at (0.535, 1.66) {$\tau\mapsto -1/\tau$\\[-1pt]sends $\rho_{0/1}$ to\\[-1pt]$1.9101\ldots i$};
  \draw[->, thin, green!25!black] (0.535, 1.60) -- (0.255, 1.50);

  \node[font=\scriptsize\bfseries, text=green!20!black, align=center,
        fill=green!16!white, fill opacity=0.90, text opacity=1, inner sep=1.2pt]
    at (-0.11, 0.74) {$\rho_{0/1}\approx 0.52352\,i$\\[-1pt]{\normalfont\scriptsize highest $E_2$-zero}};
  \draw[->, thin, green!25!black] (-0.06, 0.665) -- (-0.015, 0.562);

  \node[font=\scriptsize, text=green!28!black, align=center] at (0.0, 0.25)
    {Ford circle $C_{0/1}$\\[-1pt]{\scriptsize (unique zero per $C_{a/c}$)}};

  \node[anchor=west, font=\scriptsize, text=green!25!black] at (0.56, 0.34) {$\rho_{1/2}$};
  \draw[->, thin, green!28!black] (0.58, 0.30) -- (0.512, 0.16);

  \node[anchor=south east, font=\scriptsize, text=red!65!black] at (-0.02, 1.02) {$i$};
  \node[anchor=east, font=\scriptsize, text=red!65!black, fill=white, fill opacity=0.78, text opacity=1, inner sep=1pt] at (-0.55, 0.885) {$e^{2\pi i/3}$};
  \node[anchor=west, font=\scriptsize, text=red!65!black, fill=white, fill opacity=0.78, text opacity=1, inner sep=1pt] at ( 0.55, 0.885) {$e^{\pi i/3}$};
  \node[anchor=east, font=\scriptsize, text=red!65!black] at (-0.535, 1.323) {$-\tfrac{1}{2}+\tfrac{\sqrt{7}}{2}i$};
  \node[anchor=west, font=\scriptsize, text=red!65!black] at ( 0.535, 1.323) {$\tfrac{1}{2}+\tfrac{\sqrt{7}}{2}i$};
  \node[anchor=east, font=\scriptsize, text=red!65!black] at (-0.03, 2.00) {$2i$};
  \node[anchor=west, font=\scriptsize, text=red!65!black] at ( 0.03, 1.41) {$i\sqrt{2}$};
  \node[anchor=east, font=\scriptsize, text=red!65!black] at (-0.03, 1.73) {$i\sqrt{3}$};
\end{scope}

\path (5.45, 0);

\begin{scope}[shift={(-4.42, -1.48)}]
  \node[e2star, inner sep=1.7pt] at (0.00, 0.00) {};
  \node[e2dot, inner sep=1.4pt] at (0.35, 0.00) {};
  \node[anchor=west, font=\scriptsize, align=left] at (0.56, 0.00)
    {$E_2$-zeros $\rho_{a/c}$ (\textbf{non-CM, transcendental, $\operatorname{trdeg}=5$}, Cor.~\ref{cor:e2-zeros})};

  \node[cmdiam, inner sep=1.35pt] at (0.18, -0.56) {};
  \node[anchor=west, font=\scriptsize, align=left] at (0.56, -0.66)
    {CM points (imaginary quadratic: $\operatorname{trdeg}=3$ sharp, Nesterenko~\cite{Nes96};\\[-1pt]\textcolor{red!65!black}{\textbf{disjoint from all $E_2$-zeros}})};
\end{scope}
\end{tikzpicture}}
\caption{Conformal plot of the upper half-plane $\HH$ showing the zero-free standard fundamental domain $\mathcal{F}$, Ford circles $C_{a/c}$, computed zeros $\rho_{a/c}$ of $E_2$ (\cite[Theorem~1.1]{IJT14}, \cite[Theorem~3.1]{WY14}; for $c \ge 3$, $\operatorname{Re}\rho_{a/c}$ lies near but strictly away from $a/c$, e.g.\ $\operatorname{Re}\rho_{-1/3} \approx -0.333326 \neq -\tfrac{1}{3}$), the inversion $\tau \mapsto -1/\tau$ mapping $\rho_{0/1}$ (and more generally $\gamma_{a/c} \in \SL_2(\Z)$ sending $a/c \mapsto \infty$ for $\rho_{a/c}$) into the thin strip of fundamental-domain representatives $|\Impart z - 6/\pi| < 2.83 \times 10^{-4}$ (\cite[Theorem~5.1]{WY14}), and disjoint CM points (red diamonds). Corollary~\ref{cor:e2-zeros} proves that every zero $\rho_{a/c}$ is transcendental and that the five numbers in Corollary~\ref{cor:e2-zeros}(2) generate a field of transcendence degree $5$.}
\label{fig:e2-zeros}
\end{figure}

We begin with the three five-generator specializations obtained by fixing one algebraic coordinate in Theorem~\ref{thm:main}: first an algebraic point $\tau$, next an algebraic nome $q$, and then an algebraic curve $E/\Qbar$.

\begin{corollary}[Non-CM algebraic $\tau$ and algebraic quasi-period ratios]\label{cor:alg-tau}
For every non-CM algebraic number $\tau \in \Qbar \cap \HH$, the five numbers
\[
e^{2\pi i \tau},\qquad \pi,\qquad E_2(\tau),\qquad E_4(\tau),\qquad E_6(\tau)
\]
are algebraically independent over $\Qbar$. Equivalently, the five numbers $e^{2\pi i \tau}, \pi, j(\tau), j'(\tau), j''(\tau)$ are algebraically independent over $\Qbar$. In particular, $\pi E_2(\tau) \notin \Qbar$, and every oriented elliptic lattice with period ratio $\tau$ has transcendental quasi-period ratio $[\eta_1 : \eta_2] \notin \PP^1(\Qbar)$ (settling~\cite[Conjecture~12.1]{Seb26}).
\end{corollary}

\begin{proof}
The five-fold algebraic independence follows immediately from~\eqref{eq:main-eisenstein} and~\eqref{eq:main-j} in Theorem~\ref{thm:main}, since $\tau \in \Qbar$ contributes $0$ to the transcendence degree. In particular, $E_2(\tau) \neq 0$ and $\pi E_2(\tau) \notin \Qbar$. For any oriented lattice $\Lambda = \Z\omega_1 + \Z\omega_2$ with $\omega_2/\omega_1 = \tau$, Legendre's relation~\eqref{eq:legendre-rel} and~\eqref{eq:eisenstein-weierstrass} give $\omega_1\eta_1 = \frac{\pi^2}{3} E_2(\tau) \neq 0$ and $\eta_2/\eta_1 = \tau - 6i/(\pi E_2(\tau))$ (cf.~\cite[Proposition~12.2]{Seb26}), whence $\eta_2/\eta_1 \notin \Qbar$ and $[\eta_1 : \eta_2] \notin \PP^1(\Qbar)$.
\end{proof}

Passing instead to an algebraic nome $0 < |q| < 1$ (such as $q = 1/2$) upgrades the theorems of Barr\'e-Sirieix--Diaz--Gramain--Philibert~\cite{BDGP96} and Nesterenko~\cite{Nes96} to full five-fold algebraic independence.

\begin{corollary}[Algebraic nome $q$]\label{cor:alg-q}
For every algebraic number $q \in \Qbar$ with $0 < |q| < 1$, fix a lift $\tau \in \HH$ with $e^{2\pi i \tau} = q$ (so $\log q := 2\pi i \tau$) and write $E_{2k}(q) := E_{2k}(\tau)$, $j(q) := j(\tau)$, $j'(q) := j'(\tau)$, and $j''(q) := j''(\tau)$. Then the five numbers
\[
\pi,\qquad \log q,\qquad E_2(q),\qquad E_4(q),\qquad E_6(q)
\]
(equivalently $\pi, \log q, j(q), j'(q), j''(q)$, or the corresponding logarithmic $q$-derivatives $Dj, D^2 j$) are algebraically independent over $\Qbar$.
\end{corollary}

\begin{proof}
First, $\tau$ is necessarily non-CM: if $\tau$ were imaginary quadratic, then $2\tau \in \Qbar \setminus \Q$, so $q = e^{2\pi i \tau} = (-1)^{2\tau}$ (with $\log(-1) = i\pi$) would be transcendental by the Gel'fond--Schneider theorem~\cite{Gel34,Sch35}, contradicting $q \in \Qbar$. Since $q \in \Qbar$ and $\Qbar(\pi, \tau) = \Qbar(\pi, \log q)$, Theorem~\ref{thm:main} yields $\trdeg_{\Qbar}\Qbar(\pi, \log q, E_2(q), E_4(q), E_6(q)) \ge 5$, proving algebraic independence of all five numbers (and of $\pi, \log q, j(q), j'(q), j''(q)$ by Lemma~\ref{lem:field-equiv}(2); conversion between $\tau$-derivatives and logarithmic $q$-derivatives is invertible over $\Qbar(\pi)$).
\end{proof}

Specializing the geometric formulation~\eqref{eq:main-periods} to a fixed non-CM elliptic curve defined over $\Qbar$ gives the algebraic independence of its Tate nome from its periods and quasi-periods (see Remark~\ref{rem:llb} below for comparison with~\cite{LLB26}).

\begin{corollary}[Tate nome of a non-CM elliptic curve over $\Qbar$]\label{cor:tate-nome}
Let $E/\Qbar$ be a non-CM elliptic curve in short Weierstrass form $y^2 = 4x^3 - g_2 x - g_3$ ($g_2, g_3 \in \Qbar$), with oriented period basis $(\omega_1, \omega_2)$ ($\tau = \omega_2/\omega_1 \in \HH$), quasi-periods $(\eta_1, \eta_2)$, and Tate nome $q = e^{2\pi i \tau}$. Then the five numbers
\[
q,\qquad \omega_1,\qquad \omega_2,\qquad \eta_1,\qquad \eta_2
\]
are algebraically independent over $\Qbar$. In particular, $q$ is transcendental over the four-dimensional period and quasi-period field $\Qbar(\omega_1, \omega_2, \eta_1, \eta_2)$.
\end{corollary}

\begin{proof}
Since $g_2, g_3 \in \Qbar$ (so $j(E) \in \Qbar$), equation~\eqref{eq:main-periods} of Theorem~\ref{thm:main} gives $\trdeg_{\Qbar}\Qbar(q, \omega_1, \omega_2, \eta_1, \eta_2) \ge 5$, forcing all five generators to be algebraically independent over $\Qbar$.
\end{proof}

Dropping generators or rescaling by an arbitrary complex factor yields the one-point modular Schanuel conjecture, Nesterenko's five-number conjecture, and Sebbar's arbitrary-lattice bound.

\begin{corollary}[One-point MSCD, Nesterenko's five-number conjecture, and Sebbar's lattice bound]\label{cor:eterovic-nesterenko-sebbar}
For every non-CM point $\tau \in \HH$:
\begin{enumerate}
\item \emph{(One-point MSCD~\cite[Conjecture~3.2]{BE23}, \cite[Conjecture~2.3]{Ete25}; restated as \cite[Conjecture~6.4]{Seb26})}
\[
\trdeg_{\Qbar} \Qbar\bigl(\tau,\; j(\tau),\; j'(\tau),\; j''(\tau)\bigr) \ge 3.
\]
\item \emph{(Nesterenko's five-number conjecture~\cite[Ch.~3, \S1, Conjecture~1.11]{Nes01}, \cite[\S3.3, Conjecture~3.20]{Wal04})}
\[
\trdeg_{\Qbar} \Qbar\bigl(\tau,\; e^{2\pi i \tau},\; E_2(\tau),\; E_4(\tau),\; E_6(\tau)\bigr) \ge 4.
\]
\item \emph{(Sebbar's arbitrary-lattice conjecture~\cite[Conjecture~13.2, eq.~(13.3)]{Seb26})} For every complex lattice $\Lambda = \Z\omega_1 + \Z\omega_2$ with $\tau = \omega_2/\omega_1$ and quasi-periods $\eta_1, \eta_2$ (without requiring $g_2(\Lambda), g_3(\Lambda)$ to be algebraic over $\Q(j(\tau))$), the field $L_\Lambda := \Qbar(\tau, e^{2\pi i \tau}, j(\tau), \omega_1, \omega_2, \eta_1, \eta_2)$ satisfies
\[
\trdeg_{\Qbar} L_\Lambda \ge 4.
\]
\end{enumerate}
\end{corollary}

\begin{proof}
Parts~(1) and~(2) follow directly from~\eqref{eq:main-j} and~\eqref{eq:main-eisenstein} upon dropping the two generators $(q, \pi)$ and the single generator $\pi$, respectively. For~(3), let $\Lambda_\lambda = \Z\omega_1^{(0)} + \Z\omega_2^{(0)}$ be the period lattice of the Legendre model $E_\lambda$ from Section~\ref{sec:legendre}, so $\Lambda = \alpha \Lambda_\lambda$ for a single nonzero scalar $\alpha \in \C^\times$, with $\omega_i = \alpha \omega_i^{(0)}$ and $\eta_i = \alpha^{-1}\eta_i^{(0)}$. Adjoining $\alpha$ to $L_\Lambda$ produces a field containing $\Qbar(j(\tau), e^{2\pi i \tau}, \omega_1^{(0)}, \omega_2^{(0)}, \eta_1^{(0)}, \eta_2^{(0)})$, whose transcendence degree over $\Qbar$ is at least $5$ by~\eqref{eq:main-periods}. Since adjoining one element raises transcendence degree by at most $1$, we obtain $\trdeg_{\Qbar} L_\Lambda \ge 5 - 1 = 4$.
\end{proof}

Finally, combining Theorem~\ref{thm:main} with Chudnovsky's CM period theorem settles the transcendence and five-fold algebraic independence at every zero of Ramanujan's $E_2$ (upgrading~\cite[Theorem~6.5]{Seb26} to full five-fold independence), confirms sharpness in Corollary~\ref{cor:eterovic-nesterenko-sebbar}(3), and resolves Sebbar's conjecture on rational quasi-period ratios.

\begin{corollary}[Zeros of $E_2$ and rational quasi-period ratios]\label{cor:e2-zeros}
Let $\rho \in \HH$ be any zero of $E_2(\rho) = 0$. Then:
\begin{enumerate}
\item \emph{(\cite[Proposition~4.1]{Seb26})} $\rho$ is non-CM.
\item The five numbers
\[
\rho,\qquad e^{2\pi i \rho},\qquad \pi,\qquad E_4(\rho),\qquad E_6(\rho)
\]
are algebraically independent over $\Qbar$; equivalently, the five numbers $\rho, e^{2\pi i \rho}, \pi, j(\rho), j'(\rho)$ are algebraically independent over $\Qbar$. In particular, every zero $\rho \in \HH$ of $E_2$ is transcendental, and for the normalized lattice $\Lambda_\rho = \Z + \Z\rho$ equality holds in Corollary~\ref{cor:eterovic-nesterenko-sebbar}(3), namely $\trdeg_{\Qbar} L_{\Lambda_\rho} = 4$.
\item \emph{(Sebbar~\cite[Conjecture~3.2]{Seb26})} For every complex elliptic lattice $\Lambda = \Z\omega_1 + \Z\omega_2$ ($\tau = \omega_2/\omega_1 \in \HH$) whose quasi-periods satisfy a rational projective relation $[\eta_1 : \eta_2] \in \PP^1(\Q)$, the period ratio $\tau$ is transcendental.
\end{enumerate}
\end{corollary}

\begin{proof}
(1) Suppose for contradiction that $\rho \in \HH$ is imaginary quadratic, and choose a Weierstrass model $E/\Qbar$ ($g_2, g_3 \in \Qbar$) with oriented period basis $(\omega_1, \omega_2)$ satisfying $\omega_2/\omega_1 = \rho$. By Lemma~\ref{lem:field-equiv}(1) (valid for every oriented lattice, including CM lattices), $E_2(\rho) = 0$ implies $\eta_1 = \frac{\pi^2}{3\omega_1} E_2(\rho) = 0$. Let $A + B\rho + C\rho^2 = 0$ ($A, B, C \in \Z$, $A, C > 0$) be the primitive quadratic equation of $\rho$; the CM quasi-period relation~\cite[eq.~(3.5)]{BW25} reads $A\eta_1 - C\rho\eta_2 - \kappa\omega_2 = 0$ with $\kappa \in \Qbar$, which via $\rho\bar{\rho} = A/C$ gives $\eta_2 = \bar{\rho}\,\eta_1 + \kappa_0\,\omega_1 = \kappa_0\,\omega_1$ ($\kappa_0 := -\kappa/C \in \Qbar$). Legendre's identity~\eqref{eq:legendre-rel} then gives $\kappa_0\,\omega_1^2 = -2\pi i$, forcing $\kappa_0 \neq 0$ and $\pi \in \Qbar(\omega_1)$. This contradicts Chudnovsky's theorem~\cite{Chu76} ($\trdeg_{\Q}\Q(\pi, \omega_1) = 2$ at every CM point; see~\cite[Propositions~4.1, 4.3, and Theorem~8.1]{Seb26}, where non-CMness is deduced via Schneider's theorem). Thus $\rho$ is non-CM.

(2) Since $\rho$ is non-CM and $E_2(\rho) = 0$, equation~\eqref{eq:main-eisenstein} immediately implies that $\trdeg_{\Qbar}\Qbar(\rho\cbr e^{2\pi i \rho}\cbr \pi\cbr E_4(\rho)\cbr E_6(\rho)) \ge 5$, proving algebraic independence of all five numbers. Because $\rho$ is non-CM, $j(\rho) \notin \{0, 1728\}$, so the denominator $6j(\rho)(j(\rho) - 1728)$ is nonzero; substituting $E_2(\rho) = 0$ into~\eqref{eq:D2j} and multiplying by $\theta^2$ (using $j' = \theta Dj$ and $j'' = \theta^2 D^2 j$, where $\theta^2$ cancels identically) gives
\[
j''(\rho) = \frac{7j(\rho) - 6912}{6j(\rho)(j(\rho) - 1728)}\, j'(\rho)^2 \in \Q\bigl(j(\rho), j'(\rho)\bigr).
\]
By Lemma~\ref{lem:field-equiv}(2), $\Qbar(\rho, e^{2\pi i \rho}, \pi, E_4(\rho), E_6(\rho)) = \Qbar(\rho, e^{2\pi i \rho}, \pi, j(\rho), j'(\rho))$, establishing algebraic independence of $\rho, e^{2\pi i \rho}, \pi, j(\rho), j'(\rho)$. In particular, $\rho$ is transcendental. For the normalized lattice $\Lambda_\rho = \Z + \Z\rho$, we have $\omega_1 = 1$, $\omega_2 = \rho$, $\eta_1 = 0$, and $\eta_2 = -2\pi i$, so $L_{\Lambda_\rho} = \Qbar(\rho, e^{2\pi i \rho}, j(\rho), \pi)$ has transcendence degree at most $4$ and hence exactly $4$ by Corollary~\ref{cor:eterovic-nesterenko-sebbar}(3), confirming sharpness.

(3) Since $[\eta_1 : \eta_2] \in \PP^1(\Q)$, pick coprime integers $c_0, d_0 \in \Z$ with $d_0\eta_1 + c_0\eta_2 = 0$, and choose $a_0, b_0 \in \Z$ with $a_0 d_0 - b_0 c_0 = 1$ so that $g := \begin{pmatrix} a_0 & b_0 \\ c_0 & d_0 \end{pmatrix} \in \SL_2(\Z)$. Passing to the oriented $\Z$-basis $(\omega'_1, \omega'_2) := (d_0\omega_1 + c_0\omega_2,\; b_0\omega_1 + a_0\omega_2)$ of $\Lambda$ gives period ratio $\omega'_2/\omega'_1 = (a_0\tau + b_0)/(c_0\tau + d_0) = g\tau \in \HH$ and first quasi-period $\eta'_1 = d_0\eta_1 + c_0\eta_2 = 0$. By Lemma~\ref{lem:field-equiv}(1), $E_2(g\tau) = \frac{3\omega'_1\eta'_1}{\pi^2} = 0$, so $\rho := g\tau \in \HH$ is a zero of $E_2$ (recovering~\cite[Propositions~3.1 and~3.3]{Seb26}). Because fractional linear transformations in $\SL_2(\Z)$ preserve transcendence, part~(2) forces $\tau = g^{-1}\rho$ to be transcendental.
\end{proof}

\begin{remark}[Contemporaneous fixed-curve result]\label{rem:llb}
In the December 2026 preprint~\cite{LLB26}, Long and Le~Blanc prove a relative exponential Schanuel theorem over period fields of algebraic varieties over $\Qbar$, building on~\cite{OAI-Mon26,OAI-MT26,OAI-Sch26}. Because $2\pi i \tau = (\eta_1\omega_2 - \eta_2\omega_1)\omega_2/\omega_1$ lies in the abelian period field of a fixed curve $E/\Qbar$, the abelian-period case of their relative exponential Schanuel theorem (together with~\cite{OAI-Mon26,OAI-MT26,OAI-Sch26} and Serre's open image theorem) likewise implies that the Tate nome $q = e^{2\pi i \omega_2/\omega_1}$ is transcendental over $\Qbar(\omega_1\cbr \omega_2\cbr \eta_1\cbr \eta_2)$ in Corollary~\ref{cor:tate-nome}. The four-fold algebraic independence of $(\omega_1, \omega_2, \eta_1, \eta_2)$ for non-CM $E/\Qbar$ already follows from~\cite[Theorem~7.3]{OAI-Mon26} and Serre's open image theorem (settling Grothendieck's period conjecture for $E$); Corollary~\ref{cor:tate-nome} supplies the fifth independence of the Tate nome $q$ directly as a specialization of Theorem~\ref{thm:main} without invoking~\cite{OAI-MT26} or~\cite[Theorems~1.1 and~1.5]{OAI-Sch26}, while Theorem~\ref{thm:main} and Corollaries~\ref{cor:alg-tau}, \ref{cor:alg-q}, \ref{cor:eterovic-nesterenko-sebbar}, and~\ref{cor:e2-zeros} treat arbitrary non-CM points $\tau \in \HH$ (including transcendental $j(\tau)$) beyond fixed algebraic period fields.
\end{remark}

\section{Discussion}\label{sec:discussion}

Theorem~\ref{thm:main} advances beyond Nesterenko's 1996 lower bound $\trdeg \ge 3$ by exploiting the full five-dimensional arithmetic monodromy group $H = \GL_2 \ltimes_{\det} \Ga$ of the coupled elliptic-and-nome local system $H^1(E_\lambda) \oplus H^1(\Gm, \{1, q\})$. In the CM setting, the pure Mumford--Tate group shrinks from $\GL_2$ (dimension $4$) to a two-dimensional torus, reducing the coupled monodromy dimension from $5$ to $3$; accordingly, the CM quasi-period relation $\eta_2 = \bar{\tau}\eta_1 + \kappa_0\,\omega_1$ and Legendre's identity place $\eta_1, \eta_2, \omega_2, \log q$ inside $\Qbar(\pi, \omega_1)$, consistent with Nesterenko's sharp CM bound $\trdeg_{\Qbar}\Qbar(q, \pi, \omega_1) = 3$.

Where does this fixed-group method stop? The single-point proof relies critically on the fact that the $2$-adic monodromy group $G_{2,k}$ on a single non-CM elliptic curve plus one non-torsion unit cannot drop below $H = \GL_2 \ltimes_{\det} \Ga$ on any late fine sheet $S_k$. For $n \ge 2$ Hecke-independent points $\tau_1, \dots, \tau_n \in \HH$ (that is, lying in pairwise distinct $\GL_2^+(\Q)$-orbits), however, the approximating algebraic varieties $Z_k$ can in principle acquire growing-degree isogenies between distinct fibers $E_{\lambda_i}$ and $E_{\lambda_j}$ as $k \to \infty$, so the arithmetic monodromy group can vary with $k$ and the fixed-$H$ jet count no longer applies directly. This natural boundary motivates two central open problems.

First, extending our one-point bound to multiple Hecke-independent points---while accounting for any $\Q$-linear relations among $1, \tau_1, \dots, \tau_n$ that create multiplicative dependencies among the nomes $q_i = e^{2\pi i \tau_i}$---remains the overarching arithmetic challenge of the modular Schanuel framework~\cite[Conjecture~3.2]{BE23} and~\cite[Conjecture~2.3]{Ete25}:

\begin{conjecture}[Multi-orbit modular Schanuel with derivatives]\label{conj:multi-orbit}
Let $\tau_1, \dots, \tau_n \in \HH$ be non-CM points lying in pairwise distinct $\GL_2^+(\Q)$-orbits, with nomes $q_i = e^{2\pi i \tau_i}$, and set $r := \dim_{\Q}\bigl(\langle 1, \tau_1, \dots, \tau_n \rangle_{\Q}/\Q\bigr)$. Then
\[
\trdeg_{\Qbar} \Qbar\bigl(\tau_1, \dots, \tau_n,\; j(\tau_1), j'(\tau_1), j''(\tau_1), \dots, j(\tau_n), j'(\tau_n), j''(\tau_n)\bigr) \ge 3n,
\]
and adjoining $\pi$ together with $q_1, \dots, q_n$ raises the transcendence degree over $\Qbar$ to at least $3n + r + 1$ (in particular, to at least $4n + 1$ whenever $1, \tau_1, \dots, \tau_n$ are $\Q$-linearly independent).
\end{conjecture}

Second, although Corollary~\ref{cor:e2-zeros} settles transcendence and five-fold algebraic independence at each individual zero $\rho$ of $E_2$, the algebraic relations across distinct $\GL_2^+(\Q)$-orbits of zeros (points in the same $\GL_2^+(\Q)$-orbit being automatically algebraically dependent)---for instance, between the unique purely imaginary zero $\rho_{0/1} \in i\mathbb{R}_{>0}$ and the zeros in adjacent Ford circles~\cite{IJT14,WY14}---remain open beyond Sebbar's exclusion of nonintegral rational differences~\cite[Theorem~7.7, Corollary~7.8]{Seb26}:

\begin{question}[Joint algebraic independence of distinct zeros of $E_2$]\label{oq:e2-zeros}
Are pairwise $\GL_2^+(\Q)$-inequivalent zeros $\rho_1, \dots, \rho_n \in \HH$ of Ramanujan's weight-two Eisenstein series $E_2$ algebraically independent over $\Qbar$? Assuming $1, \rho_1, \dots, \rho_n$ are $\Q$-linearly independent (as implied by a positive answer to the first question), are the $4n + 1$ numbers $\pi$ and $\rho_i, e^{2\pi i \rho_i}, E_4(\rho_i), E_6(\rho_i)$ ($1 \le i \le n$) algebraically independent over $\Qbar$?
\end{question}

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.

\end{document}